\documentclass[11pt]{amsart}
\usepackage{amssymb,amsmath,mathtools}
\usepackage[margin=1.15in]{geometry}
\usepackage{booktabs,array}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\theoremstyle{definition}

\newcommand{\R}{\mathbb{R}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\Tt}{T_3}
\newcommand{\Hs}{\mathcal H}
\newcommand{\conv}{\operatorname{conv}}

\newcommand{\suppdoi}{10.5281/zenodo.23720965}

\hypersetup{pdftitle={The 24-cell conjecture in the all-contact case and near D4},pdfauthor={Tejasvi Singh Tomar}}

\title{The 24-cell conjecture in the all-contact case and near $D_4$}
\author{Tejasvi Singh Tomar}
\date{}

\begin{document}
\begin{abstract}
The 24-cell conjecture states that every Voronoi cell of a packing of unit balls in $\R^4$ has volume at least~$8$, the volume of the regular 24-cell. It implies that no packing of equal balls in $\R^4$ is denser than the lattice packing $D_4$. We prove the conjecture for two classes of cells; in each class, equality holds only for the $D_4$ root configuration. The first consists of the cells whose ball touches every ball centred at distance less than $2\sqrt2$ from its centre, and its proof uses a certificate at the second level of the Lasserre hierarchy. The second consists of the cells whose $24$ nearest centres lie in an explicit neighbourhood of the $D_4$ configuration, whatever the other centres are. For them the volume is at least $8$ plus a fixed multiple of the total outward displacement of the $24$ centres, which we prove by a quantitative rigidity estimate and a second-order expansion of the volume about $D_4$. Our proofs for both classes are computer-assisted and partly formalised in Lean.
\end{abstract}
\maketitle

\section{Introduction}

Let $\mathcal P\subset\R^4$ be the set of centres of a packing of unit balls, so that distinct centres are at distance at least~$2$. The Voronoi cell of $c\in\mathcal P$ is
\[
V_c=\{x\in\R^4:\ |x-c|\le |x-y| \text{ for all } y\in\mathcal P\}.
\]
For the lattice $D_4$, scaled to minimal distance~$2$, every Voronoi cell is a regular 24-cell with inradius~$1$ and volume~$8$. The \emph{24-cell conjecture} states that $\vol(V_c)\ge 8$ for every packing and every centre.

The conjecture implies that the density of a packing of equal balls in $\R^4$ is at most $\pi^2/16$, the density of $D_4$, so that $D_4$ would be the densest packing in $\R^4$~\cite{Mus18}. Among lattice packings this was proved by Korkine and Zolotareff~\cite{KZ}, while for general packings the best proved upper bound on the density is $0.63611$, from the three-point bounds of Cohn, de~Laat and Salmon~\cite{CdLS}. In dimension three the analogous volume statement for the densest lattice packing is false: by the dodecahedral theorem of Hales and McLaughlin~\cite{HM}, the smallest Voronoi cell of a packing of unit balls is the regular dodecahedron of inradius~$1$, not the cell of the face-centred cubic lattice~\cite{Mus18}. A proof of the full conjecture has been announced by Bhattacharjee, Bhattacharya, Mandal and Bhattacharya~\cite{BBMB}. The subsection at the end of this section relates our results to it and to their later draft~\cite{BBMBd}.

The centres that touch a given ball form a kissing configuration. In dimension~$4$ the kissing number is $24$, the number of contacts in $D_4$, by Musin's theorem~\cite{Mus}, and the configuration of $24$ contact points is unique up to isometry~\cite{LLdMK}. Musin~\cite{Mus18} proposed to approach the conjecture itself by semidefinite bounds for the centres around a given one, extending those for spherical codes, together with isoperimetric inequalities for polyhedra. Our proof of Theorem~\ref{thm:main} below combines the two kissing theorems with the semidefinite part of this proposal.

The conjecture is sharp at $D_4$, where the $24$ nearest centres touch the central ball and every other centre is at distance at least $2\sqrt2$. Our first result treats the cells in which, as in $D_4$, every centre at distance less than $2\sqrt2$ touches the central ball.

\begin{theorem}\label{thm:main}
Let $c\in\mathcal P$, and suppose that every centre $y\in\mathcal P$ with $0<|y-c|<2\sqrt2$ satisfies $|y-c|=2$. Then $\vol(V_c)\ge 8$, with equality if and only if the centres at distance~$2$ from $c$ form a translate of a $D_4$ root system scaled by~$\sqrt2$.
\end{theorem}

The proof bounds $\vol(V_c)$ from below by a quantity $\Tt$, obtained from the caps that the neighbouring centres cut from the ball $B=B(c,\sqrt2)$ by inclusion--exclusion truncated at the third order. For contact configurations, $\Tt$ depends only on the kissing configuration $C\subset S^3$ of contact directions. An exact certificate for the second level of the Lasserre hierarchy, in the form developed by de~Laat, Leijenhorst and de~Muinck Keizer~\cite{LLdMK}, together with interval bounds for the polynomial approximations it uses, shows $\Tt(C)>8$ whenever $|C|\le23$. The two kissing theorems recalled above dispose of $|C|\ge24$. We also show that, for every packing, no point of $B$ lies in five caps (Proposition~\ref{prop:four}), which identifies the loss in this bound exactly.

Our second result concerns configurations close to that of $D_4$. Let $u_1,\dots,u_{24}$ be the vectors of the $D_4$ root system scaled to unit length. For unit vectors $W=(w_1,\dots,w_{24})$ put
\[
d(W)=\min_{R\in O(4)}\ \min_{\pi}\ \Bigl(\sum_{i=1}^{24}|w_{\pi(i)}-Ru_i|^2\Bigr)^{1/2},
\]
the minimum over orthogonal maps $R$ and permutations $\pi$ of $\{1,\dots,24\}$.

\begin{theorem}\label{thm:local}
Let $c\in\mathcal P$, and let $y_1,\dots,y_{24}\in\mathcal P\setminus\{c\}$ be distinct. Put $\delta_i=|y_i-c|-2$ and $w_i=(y_i-c)/|y_i-c|$, and suppose that
\[
d(W)\le\tfrac25\qquad\text{and}\qquad\sum_{i=1}^{24}\delta_i\le\tfrac3{100} .
\]
Then
\[
\vol(V_c)\ \ge\ 8+0.2437\cdot\frac12\sum_{i=1}^{24}\delta_i .
\]
In particular $\vol(V_c)\ge8$, with equality if and only if $\{y_1-c,\dots,y_{24}-c\}=2R\{u_1,\dots,u_{24}\}$ for some $R\in O(4)$. In that case $V_c$ is the regular 24-cell cut out by these $24$ centres.
\end{theorem}

The packing condition gives $\delta_i\ge0$, and nothing is assumed about the other centres of $\mathcal P$. The bound $d(W)\le\frac25$ only starts the rigidity argument, which then confines $d(W)$ below $0.022$; in particular, $y_1,\dots,y_{24}$ are the $24$ centres nearest to $c$ (Remark~\ref{rem:effective}). The proof shows that the first-order gain from the outward displacement outweighs all losses (Section~\ref{sec:local} begins with an outline).

We develop the truncated bound in Section~\ref{sec:trunc}, give the certificate in Section~\ref{sec:cert}, control its polynomial approximations in Section~\ref{sec:approx} and complete the proof of Theorem~\ref{thm:main} in Section~\ref{sec:proof}. Section~\ref{sec:remarks} contains remarks on the relaxation, and we prove Theorem~\ref{thm:local} in Section~\ref{sec:local}. Results marked \emph{computer-assisted} rest on finite computations, which Section~\ref{sec:lean} describes together with the parts of both proofs that are formalised in Lean. Appendix~\ref{app:proofs} contains the longer proofs of Section~\ref{sec:local}.

\subsection*{\texorpdfstring{Relation to~\cite{BBMB} and~\cite{BBMBd}}{Relation to [2] and [3]}}
The proof of the full conjecture announced in~\cite{BBMB} treats cells according to their number of contacts, using a covering estimate, a semidefinite certificate and the uniqueness of the $D_4$ root system. The later public draft~\cite{BBMBd} states the bound for every cell except those with $24$ to $27$ other centres within distance~$\sqrt6$ of the centre, not all at distance~$2$. For part of this excluded class it has further results, among them a local result near $D_4$ and the bound for the $24$ centres of the root configuration pushed outwards along their own directions.

The statement of~\cite{BBMBd} covers the cells of Theorem~\ref{thm:main}, for which we give an independent proof, based on an exact certificate for the second level of the Lasserre hierarchy. The configurations of Theorem~\ref{thm:local} with $\sum_i\delta_i>0$ lie in the excluded class (Remark~\ref{rem:effective}). Theorem~\ref{thm:local} contains the local result of~\cite{BBMBd}, allows a total outward displacement $7.5$ times larger and gives an explicit linear bound.

From~\cite{BBMB} we take the truncated inclusion--exclusion bound and its value at $D_4$, which we reprove in Section~\ref{sec:trunc}; the distance $d(W)$; and the rigidity operator of the $D_4$ contact graph with its constant stress (Lemma~\ref{lem:Lambda}) and its spectrum, which we recheck. From~\cite{BBMBd} we take the inversion hull (Lemma~\ref{lem:hull}) and the rigidity argument with slack (Lemma~\ref{lem:rigid}).

\section{The truncated cell}\label{sec:trunc}

Fix a packing and translate so that $c=0$. Let $B=\{x:|x|<\sqrt2\}$. For a centre $y\ne0$ put
\[
H_y=\{x:\ \langle x,y\rangle>|y|^2/2\}=\{x:\ |x-y|<|x|\},\qquad K_y=H_y\cap B .
\]
Since $V_0$ is closed and each $H_y$ is open, $V_0=\R^4\setminus\bigcup_y H_y$, so $V_0\cap B=B\setminus\bigcup_y K_y$. If $|y|\ge 2\sqrt2$, then every $x\in H_y$ has $|x|\ge\langle x,y\rangle/|y|>|y|/2\ge\sqrt2$, so $K_y=\emptyset$. Write $Y$ for the finite set of centres with $0<|y|<2\sqrt2$, and let $S_k$ be the sum, over all $k$-element subsets of $Y$, of the volumes of the intersections of the corresponding caps.

\begin{proposition}\label{prop:four}
No point of $B$ lies in five of the sets $K_y$. Consequently
\[
\vol(V_0\cap B)=2\pi^2-S_1+S_2-S_3+S_4 .
\]
\end{proposition}

\begin{proof}
Let $x\in B$ lie in $K_{y_1},\dots,K_{y_m}$, and put $p_0=0$ and $p_i=y_i$. Each $p_i$ satisfies $|p_i-x|\le |x|$, and $|p_i-p_j|\ge2$ for $i\ne j$. Hence
\[
\langle p_i-x,\,p_j-x\rangle=\tfrac12\bigl(|p_i-x|^2+|p_j-x|^2-|p_i-p_j|^2\bigr)\le |x|^2-2<0 .
\]
The $m+1$ vectors $p_i-x$ are nonzero and have pairwise negative inner products. In $\R^4$ there are at most five such vectors, so $m\le4$. Inclusion--exclusion over the caps covering a point therefore ends at order four, and $\vol(B)=2\pi^2$.
\end{proof}

Put
\[
\Tt(Y)=2\pi^2-S_1+S_2-S_3 .
\]
Since at most four caps meet, $S_4$ is the volume of the set of points of $B$ that lie in four caps.

\begin{corollary}\label{cor:loss}
$\vol(V_0)\ \ge\ \vol(V_0\cap B)\ =\ \Tt(Y)+S_4\ \ge\ \Tt(Y)$.
\end{corollary}

The inequality $\vol(V_0\cap B)\ge \Tt(Y)$ is~\cite[Lemma~7.32]{BBMB}, stated there for contact configurations together with its equality case. Corollary~\ref{cor:loss} shows that, in every packing, its loss is exactly $S_4$.

\begin{proposition}\label{prop:mono}
If a centre moves radially outward, or is removed, then $\Tt(Y)$ does not decrease. Moving a centre of $Y$ radially inward strictly decreases it.
\end{proposition}

\begin{proof}
For $x\in B$ let $k(x)$ be the number of caps containing $x$. Then $\Tt(Y)=\int_B b(k(x))\,dx$ with $b(k)=1-k+\binom k2-\binom k3$, and $b(k)-b(k-1)=-(k-2)(k-3)/2\le0$ for $k\ge1$. Moving $y$ outward along its ray shrinks $H_y$, and removing $y$ removes it, so $k(x)$ does not increase anywhere. For an inward move of $y\in Y$ the gained region contains points near $y/2$. This point lies in no other half-space $H_{y'}$, because the packing condition gives $|y/2-y'|^2-|y/2|^2=\frac12\bigl(|y'|^2+|y-y'|^2-|y|^2\bigr)\ge(8-|y|^2)/2>0$. There $k$ goes from $0$ to $1$ and $b$ from $1$ to $0$.
\end{proof}

\subsection*{Contact configurations}
Suppose now that every $y\in Y$ has $|y|=2$. Then $y=2w$ with $w\in S^3$, and $|y-y'|\ge2$ means $\langle w,w'\rangle\le\frac12$. The directions form a \emph{kissing configuration} $C\subset S^3$: a finite set of unit vectors with pairwise inner products in $[-1,\frac12]$. All caps are cut off by hyperplanes at distance~$1$. Let $\omega_1$ be the volume of one such cap of $B$, let $\omega_2(u)$ be the volume of the intersection of two caps whose normals have inner product~$u$, and let $\omega_3(u,v,t)$ be the analogous volume for three caps. Then
\[
\Tt(C)=2\pi^2-\omega_1|C|+\sum_{\{w,w'\}\subset C}\omega_2(\langle w,w'\rangle)-\sum_{\{w,w',w''\}\subset C}\omega_3(\langle w,w'\rangle,\langle w,w''\rangle,\langle w',w''\rangle).
\]

\begin{lemma}\label{lem:positive}
If $k$ caps of a contact configuration share a point of $B$, then their normals have pairwise positive inner products. In particular $\omega_2(u)=0$ for $u\le0$. For three of the normals, with Gram matrix $G$ and pairwise inner products $u,v,t\le\frac12$, we have $\omega_3(u,v,t)>0$ if and only if
\[
q(u,v,t)=4uvt-(u+v+t-1)^2=2\det G-\mathbf 1^{\top}\operatorname{adj}(G)\,\mathbf 1>0 .
\]
\end{lemma}

\begin{proof}
If $x\in B$ satisfies $\langle x,w_i\rangle>1$, then the angle between $x$ and $w_i$ has cosine greater than $1/|x|>1/\sqrt2$. Any two of the $w_i$ are therefore at angle less than $\pi/2$. Now let three caps meet in $B$. By the first part their inner products $u,v,t$ lie in $(0,\frac12]$, so $\det G=1+2uvt-u^2-v^2-t^2\ge\frac14$. The entries of $\operatorname{adj}(G)\mathbf 1$ are $(1-t)(1+t-u-v)$ and its cyclic analogues, all positive. Let $x_0\in\operatorname{span}\{w_1,w_2,w_3\}$ satisfy $\langle x_0,w_i\rangle=1$ for each $i$. Then $x_0=\sum_i\lambda_iw_i$ with $\lambda=G^{-1}\mathbf 1>0$, and $|x_0|^2=\mathbf 1^{\top}G^{-1}\mathbf 1$. Every $x$ in the intersection of the three closed half-spaces satisfies
\[
|x|^2\ \ge\ |x_0|^2+2\langle x-x_0,x_0\rangle\ =\ |x_0|^2+2\sum_i\lambda_i\bigl(\langle x,w_i\rangle-1\bigr)\ \ge\ |x_0|^2 ,
\]
so $\mathbf 1^{\top}G^{-1}\mathbf 1<2$. Since $\operatorname{adj}G=(\det G)\,G^{-1}$, we get $q=\det G\,(2-\mathbf 1^{\top}G^{-1}\mathbf 1)>0$. Conversely, let $q>0$. If $\det G=0$, then $\operatorname{adj}G$ is positive semidefinite and $q=-\mathbf 1^{\top}\operatorname{adj}(G)\mathbf 1\le0$. Hence $\det G>0$ and $|x_0|^2=\mathbf 1^{\top}G^{-1}\mathbf 1<2$, and for small $\varepsilon>0$ the point $(1+\varepsilon)x_0$ lies in all three caps. The identity for $q$ is a direct expansion.
\end{proof}

\begin{lemma}[{\cite[Prop.~7.34]{BBMB}}]\label{lem:D4}
For the $D_4$ root system, normalised to unit vectors, $\Tt=8$.
\end{lemma}

\begin{proof}
The Voronoi cell of $\sqrt2D_4$ is the regular 24-cell with inradius $1$, circumradius $\sqrt2$ and volume~$8$, so $\vol(V_0\cap B)=8$. The lattice $\sqrt2D_4$ has no vectors of length strictly between $2$ and $2\sqrt2$, so $Y$ consists of the $24$ contacts. The inner products of distinct roots lie in $\{-1,-\frac12,0,\frac12\}$. The eight roots at inner product $\frac12$ with a fixed root form the vertices of a cube, two of them being at inner product $\frac12$ exactly when they are adjacent. A cube has no triangles, so no four roots have all six inner products equal to $\frac12$. By Lemma~\ref{lem:positive} no point of $B$ lies in four caps, so $S_4=0$, and Corollary~\ref{cor:loss} gives $\Tt=8$.
\end{proof}

Numerically,
\[
\omega_1\approx0.7460119958,\qquad \omega_2(\tfrac12)\approx0.0760762771,\qquad \omega_3(\tfrac12,\tfrac12,\tfrac12)\approx0.0118567031,
\]
and Lemma~\ref{lem:D4} reads $2\pi^2-24\omega_1+96\,\omega_2(\tfrac12)-96\,\omega_3(\tfrac12,\tfrac12,\tfrac12)=8$.

\section{A level-two certificate}\label{sec:cert}

We use the second level of the Lasserre hierarchy for spherical codes in the form of~\cite{LLdMK}, which built on~\cite{dLV}. The dual objects are a kernel $K$ on $\mathcal I_2$, the subsets of $S^3$ of size at most two, invariant under the orthogonal group and positive semidefinite in the sense of~\cite{LLdMK}. For a finite set $S$ of at most four points put
\[
A_2K(S)=\sum_{\substack{J,J'\in\mathcal I_2\\ J\cup J'=S}}K(J,J').
\]
Positive semidefiniteness of $K$, applied to the indicator vector of the subsets of a finite code $C$, gives
\begin{equation}\label{eq:psd}
0\ \le\ \sum_{J,J'\subseteq C,\ |J|,|J'|\le2}K(J,J')\ =\ K(\emptyset,\emptyset)+\sum_{\emptyset\ne S\subseteq C,\ |S|\le4}A_2K(S).
\end{equation}
In the symmetry-reduced form of~\cite{LLdMK}, $A_2K(S)$ is an $S_{|S|}$-invariant polynomial in the pairwise inner products of $S$. We use the degree parameters $(d_1,\delta)=(14,16)$ of~\cite{LLdMK}, and with these every such polynomial has degree at most $16$.

The objective is encoded by right-hand sides on pieces of the configuration spaces. Write $D=[-1,\frac12]$, and call a finite set of points \emph{admissible} if its pairwise inner products lie in $D$ and its Gram matrix is positive semidefinite. Let $p_2$ be a polynomial of degree at most $16$ in one variable, and let $p_3$ be an $S_3$-invariant polynomial of degree at most $16$ in three variables. The pieces are:
\begin{itemize}
\item singletons, with right-hand side $-\omega_1^+$, where $\omega_1^+$ is a rational number with $\omega_1\le\omega_1^+$;
\item pairs with $u\in[-1,0]$, right-hand side $0$, and pairs with $u\in[0,\frac12]$, right-hand side $p_2(u)$;
\item admissible triples with $q\le0$, right-hand side $0$, and admissible triples with $q\ge0$, right-hand side $-p_3$;
\item admissible quadruples, right-hand side~$0$.
\end{itemize}
On each piece we require an identity $A_2K(S)+\Sigma(S)=c(S)$, where $\Sigma$ is a sum of terms $g\cdot h$ with $h$ a sum of squares and $g$ a polynomial that is nonnegative on the piece. Put $s(x)=(x+1)(\frac12-x)$. For pairs on $[a,b]$ the polynomials $g$ are $1$ and $(u-a)(b-u)$. For triples they are $1$, the elementary symmetric functions of $s(u),s(v),s(t)$, the Gram determinant, and $-q$ or $q$ on the two triple pieces. For quadruples they are $1$, the elementary symmetric functions of the values of $s$ at the six inner products, the Gram determinant, and the elementary symmetric functions of the four $3\times3$ principal minors of the Gram matrix. In the singleton identity we add a variable $\mu\ge0$, giving $A_2K(\{x\})+r-\mu=-\omega_1^+$ with a constant $r\ge0$.

\begin{proposition}\label{prop:duality}
Suppose the identities hold, with $\mu\ge0$ and $K(\emptyset,\emptyset)+23\mu=\kappa$. Then every kissing configuration $C$ with $|C|\le23$ satisfies
\[
F(C):=2\pi^2-\omega_1^+|C|+\sum_{\substack{\{w,w'\}\subset C\\ u\ge0}}p_2(u)-\sum_{\substack{\text{triples}\\ q\ge0}}p_3\ \ \ge\ 2\pi^2-\kappa .
\]
\end{proposition}

\begin{proof}
Assign each pair with $u\ge0$ to the second pair piece and every other pair to the first. Assign each triple with $q\ge0$ to the second triple piece and every other triple to the first. Quadruples form a single piece. On the assigned piece $\Sigma\ge0$, so $A_2K(S)\le c(S)$. For singletons, $A_2K(\{x\})\le\mu-\omega_1^+$. Substituting into~\eqref{eq:psd} gives $0\le K(\emptyset,\emptyset)+|C|(\mu-\omega_1^+)+\sum p_2-\sum p_3$. Since $|C|\mu\le23\mu$, this becomes $F(C)\ge2\pi^2-K(\emptyset,\emptyset)-23\mu=2\pi^2-\kappa$.
\end{proof}

\begin{theorem}[computer-assisted]\label{thm:cert}
There is a solution of the identities above in exact rational arithmetic with $\mu>0$ and $\kappa=1828197/156250$. Hence $F(C)\ge 2\pi^2-1828197/156250=8.0387480021787\ldots$ for every kissing configuration with at most $23$ points.
\end{theorem}

The certificate, computed with the clustered low-rank solver of~\cite{LdL} and rounded to exact rationals, is in the supplement~\cite{supp}. Each zonal matrix entry, indexed as in~\cite{LLdMK} by a signature $\lambda=(\lambda_1,\lambda_2)$, was checked to have degree $|\lambda|=\lambda_1+\lambda_2$, and the sum-of-squares terms have degree at most $16$ by construction. So both sides of each identity are polynomials of degree at most~$16$, and exact equality at the pair samples and on the principal lattices of Table~\ref{tab:verif}, which are unisolvent for all such polynomials~\cite{Nic,CY}, proves the identities.

\section{The polynomial approximations}\label{sec:approx}

The function $F$ uses $\omega_1^+$, $p_2$ and $p_3$ in place of $\omega_1$, $\omega_2$ and $\omega_3$. Lemma~\ref{lem:approx} below bounds the errors (Table~\ref{tab:verif}). The volume $\omega_2$ has a closed form. For $\omega_3$ the partial derivative $\partial\omega_3/\partial u$ has a closed form in terms of a one-dimensional integral, and $\omega_3$ is enclosed by certified one-dimensional integration~\cite{Arb}. The same formula bounds the derivatives of $\omega_3-p_3$ over each box of a cover of the triple piece.

\begin{lemma}[computer-assisted]\label{lem:approx}
Let $\varepsilon_2=2.8111\cdot10^{-12}$ and $\varepsilon_3=10^{-6}$. Then
\begin{enumerate}
\item $\omega_1\le\omega_1^+$;
\item $p_2(u)\le\omega_2(u)+\varepsilon_2$ for $u\in[0,\frac12]$;
\item $p_3(u,v,t)\ge\omega_3(u,v,t)-\varepsilon_3$ for every admissible triple with $q(u,v,t)\ge0$.
\end{enumerate}
\end{lemma}

By Lemma~\ref{lem:positive}, $\omega_2=0$ on $[-1,0]$ and $\omega_3=0$ on admissible triples with $q\le0$. The right-hand side $0$ on those pieces is therefore exact.

\section{Proof of \texorpdfstring{Theorem~\ref{thm:main}}{Theorem 1.1}}\label{sec:proof}

By Corollary~\ref{cor:loss} it suffices to show $\Tt(C)\ge8$ for every kissing configuration $C\subset S^3$, with equality only for $D_4$. By~\cite{Mus} we have $|C|\le24$, and by~\cite{LLdMK} a configuration with $|C|=24$ is a $D_4$ root system, for which $\Tt=8$ by Lemma~\ref{lem:D4}.

Let $|C|\le23$. Then $C$ has at most $253$ pairs and $1771$ triples. Lemmas~\ref{lem:positive} and~\ref{lem:approx} give
\[
\Tt(C)\ \ge\ F(C)-253\,\varepsilon_2-1771\,\varepsilon_3 ,
\]
since the singleton term only improves, the pair and triple terms on the pieces with right-hand side $0$ are exact, and each remaining term loses at most $\varepsilon_2$ or $\varepsilon_3$. Theorem~\ref{thm:cert} then gives
\[
\Tt(C)\ \ge\ 2\pi^2-\frac{1828197}{156250}-253\,\varepsilon_2-1771\,\varepsilon_3=8.0369770014675\ldots>8 .
\]

If $\vol(V_0)=8$, then $\Tt(C)\le8$ by Corollary~\ref{cor:loss}, so $C$ is a $D_4$ root system and $V_0$ is the regular 24-cell. Conversely, if the contacts form $\sqrt2$ times a $D_4$ root system, their half-spaces cut out a regular 24-cell of circumradius $\sqrt2$. Every other centre $y$ has $|y|\ge2\sqrt2$, so $H_y$ lies in $\{|x|>\sqrt2\}$ and misses the cell. Hence $V_0$ is this 24-cell and $\vol(V_0)=8$. \qed

\section{Remarks on the relaxation}\label{sec:remarks}

\begin{remark}[The bound on the number of points]\label{rem:cap}
The values in this remark are floating-point solutions of the semidefinite programs. Without the constraint $|C|\le23$, the relaxation gives only $\Tt\ge7.9617$ at degrees $(14,16)$ and $7.9932$ at degrees $(16,18)$; at $(14,16)$ the numbers of pairs, triples and quadruples of its optimal moment vector are close to those of a mixture of a $23$-point and a $24$-point configuration, which the bound on $|C|$ excludes. The bound $|C|\le23.5$, which is equivalent for integer sizes, gives $7.9807$. For the exact truncated volume $\Tt+S_4$ of Corollary~\ref{cor:loss} the values are $7.9953$ without a bound and $8.0239$ with $|C|\le23.5$. Whether the relaxation for $\Tt+S_4$ reaches $8$ without a bound on $|C|$ at some degree is open.
\end{remark}

\begin{remark}[The packing constraint is needed]\label{rem:poly}
The bound concerns cells whose facets come from a kissing configuration. Without the angular constraint it fails. The polytope $\{x:\langle x,q_i\rangle\le1,\ i=1,\dots,24\}$ for the rational vectors $q_i$ listed in the supplement contains the unit ball and has $24$ facets, yet its volume is $7.9655697\ldots<8$. This was computed exactly, by two independent methods~\cite{supp}. Its normals have minimal angle about $54.6^\circ$. A volume below $8$ in this setting was observed numerically in the code accompanying~\cite{BBMB}. So no argument about facet directions alone, in the manner of Fejes T\'oth's bound for polyhedra with twelve faces containing a ball~\cite{FT}, can give the conjecture. Any proof must use the $60^\circ$ separation.
\end{remark}

\begin{remark}[Beyond contacts]\label{rem:beyond}
For a general cell, the centres at distance between $2$ and $2\sqrt2$ cut smaller caps from $B$, and Proposition~\ref{prop:four} still applies. The natural extension of Theorem~\ref{thm:cert} is a level-two relaxation in which each point carries its distance as a label. By Proposition~\ref{prop:mono}, rounding labels down is valid, but near $D_4$ the bound grows only linearly in the displacement, so such a relaxation must keep the labels continuous there. Theorem~\ref{thm:local} treats the configurations near $D_4$ by a local argument instead.
\end{remark}

\section{A neighbourhood of \texorpdfstring{$D_4$}{D4}}\label{sec:local}

This section proves Theorem~\ref{thm:local}. We translate so that $c=0$ and write $\rho$ and $\sigma$ for the two bounds in the hypothesis, so that $d(W)\le\rho$ and $\sum_i\delta_i\le\sigma$. Put
\[
h_i=\tfrac12|y_i|,\qquad \eta_i=h_i-1=\tfrac12\delta_i,\qquad s=\sum_{i=1}^{24}\eta_i,\qquad w_i=\frac{y_i}{|y_i|} .
\]
The packing condition gives $\eta_i\ge0$, and the hypothesis gives $\eta_i\le\bar\eta:=\sigma/2$ and $s\le\sigma/2$, so that $|\eta|^2\le\bar\eta s$. Since $H_{y_i}=\{x:\langle x,w_i\rangle>h_i\}$, the cell lies in the polytope
\[
P=\{x:\ \langle x,w_i\rangle\le h_i,\ i=1,\dots,24\},
\]
and we put $\mathcal F=\vol(P\cap B)$, with $B=\{|x|<\sqrt2\}$ as in Section~\ref{sec:trunc}. The argument works for any $(\rho,\sigma)$ satisfying the conditions collected in Section~\ref{ssec:assembly}, and it gives $\vol(V_0)\ge8+\Gamma s$ with an explicit constant $\Gamma=\Gamma(\rho,\sigma)>0$. The values in Theorem~\ref{thm:local} are one certified instance, the row $(\rho,\sigma)=(\tfrac25,\tfrac3{100})$ of Table~\ref{tab:pairs}, which we call the \emph{main row}.

The proof compares the first-order gain with the losses. By Lemma~\ref{lem:hull}, the cell contains $P\cap J$, where $J$ is the inversion hull of Section~\ref{ssec:hull}, so $\vol(V_0)$ is at least $\mathcal F$ minus the \emph{hull deficit} $\vol((P\cap B)\setminus J)$. In Section~\ref{ssec:decomp} we write $\mathcal F$ as an inclusion--exclusion sum $\Phi$, the analogue of $\Tt$, up to a small term from squares of caps, and in Section~\ref{ssec:smooth} we expand $\Phi$ about $D_4$: to first order it grows by $\frac43s$, the quadratic part is controlled by exact matrices, and the third-order remainder is explicit. In Section~\ref{ssec:deficit} we bound the hull deficit by quadratic terms. All these losses are quadratic in the tilt $\tau$ and the pushes $\eta$. The rigidity estimate of Section~\ref{ssec:rigid} bounds $|\tau|$ by a multiple of $s$, and $|\eta|^2\le\bar\eta s$, so in the region of Theorem~\ref{thm:local} the losses add up to less than $\frac43s$, and the first-order gain dominates them. The budget and the assembly of the bound are in Section~\ref{ssec:assembly}.

\subsection{The root system}\label{ssec:roots}

The roots of $D_4$ are the $24$ vectors $\pm e_p\pm e_q$ with $p<q$, and $u_i$ is the $i$th root divided by $\sqrt2$. Two distinct $u_i,u_j$ have inner product $\frac12$ on a set $T$ of $96$ pairs, $0$ on a set $O$ of $72$ pairs, $-\frac12$ on $96$ pairs and $-1$ on $12$. The pairs in $T$ are the \emph{contact pairs}. Each $u_i$ lies in eight of them, and its eight contact neighbours sum to $4u_i$. A \emph{contact triangle} is a set of three roots any two of which form a contact pair. There are $96$ contact triangles, each contact pair lies in exactly three of them and each root in twelve, and no four roots are pairwise in contact (proof of Lemma~\ref{lem:D4}).

The $24$ \emph{vertex directions} $v_1,\dots,v_{24}$ are the unit vectors $\pm e_p$ and $\frac12(\pm1,\pm1,\pm1,\pm1)$. Each inner product $\langle u_i,v_k\rangle$ is $0$ or $\pm1/\sqrt2$. For each $k$ the set
$N(k)=\{i:\langle u_i,v_k\rangle=1/\sqrt2\}$ has six elements. It consists of three orthogonal pairs $\{a_{kj},a'_{kj}\}$, $j=1,2,3$, and its other twelve pairs are contact pairs. With $f_{kj}=(u_{a_{kj}}-u_{a'_{kj}})/\sqrt2$, the vectors $v_k,f_{k1},f_{k2},f_{k3}$ are orthonormal, and the six roots in $N(k)$ are $(v_k\pm f_{kj})/\sqrt2$. In particular $u_{a_{kj}}+u_{a'_{kj}}=\sqrt2\,v_k$. Each orthogonal pair lies in exactly one set $N(k)$, each contact pair in exactly three and each root in exactly six. A \emph{square} is the union of two orthogonal pairs of the same $N(k)$; there are $72$ squares. The polytope
\[
J_0=\conv\{2u_1,\dots,2u_{24}\}=\{x:\ \langle x,v_k\rangle\le\sqrt2\ \text{for all }k\}
\]
is a 24-cell with inradius $\sqrt2$. Its facet with normal $v_k$ is the octahedron $\conv\{2u_b:b\in N(k)\}$, which touches the sphere $|x|=\sqrt2$ at $\sqrt2\,v_k$.

For each $i$ fix a $4\times3$ matrix $B_i$ whose columns form an orthonormal basis of $u_i^\perp$. A \emph{tilt} is a vector $\tau=(\tau_1,\dots,\tau_{24})\in(\R^3)^{24}=\R^{72}$, and we write $t_i=B_i\tau_i\in u_i^\perp$, so that $|\tau|^2=\sum_i|t_i|^2$. The \emph{rigidity operator} $\Lambda:\R^{72}\to\R^T$ and its analogue $\Lambda_O:\R^{72}\to\R^O$ on orthogonal pairs are
\[
(\Lambda\tau)_{ij}=\langle t_i,u_j\rangle+\langle u_i,t_j\rangle\quad(\{i,j\}\in T),\qquad
(\Lambda_O\tau)_{ij}=\langle t_i,u_j\rangle+\langle u_i,t_j\rangle\quad(\{i,j\}\in O).
\]
The vector $\Lambda\tau$ is the first-order change of the contact inner products when each $u_i$ moves to $u_i+t_i$.

The exact computations in~\cite{supp} use other coordinates: $t_i=B_i^{\rm s}\tau_i^{\rm s}$, where $\sqrt2\,B_i^{\rm s}$ is an integer $4\times3$ matrix whose columns are orthogonal, lie in $u_i^\perp$ and have lengths $\sqrt2,1,1$. So the columns of $B_i^{\rm s}$ have Gram matrix $\mathrm{diag}(1,\frac12,\frac12)$. In the coordinates $\tau^{\rm s}$, the matrices of $\Lambda$ and $\Lambda_O$ are rational, and so are the matrices of the quadratic forms given by $N_0$ in Lemma~\ref{lem:rigid} and by $\Hs$ in Lemma~\ref{lem:deriv}. Positive semidefiniteness, eigenvalues, Schur complements and norms refer to the Euclidean inner product and do not depend on the coordinates. In~\cite{supp} they are computed exactly in the coordinates $\tau^{\rm s}$, with this Gram matrix.

\begin{lemma}\label{lem:Lambda}
\begin{enumerate}
\item The eigenvalues of $\Lambda^{\top}\Lambda$ are $0,1,\frac52,3,4$, with multiplicities $6,29,8,21,8$, and $\ker\Lambda=\{(B_i^{\top}Au_i)_i:\ A\in\mathfrak{so}(4)\}$. Hence $|\Lambda\tau|\ge|\tau|$ for $\tau\perp\ker\Lambda$, and $\|\Lambda\|=2$.
\item $\sum_{\{i,j\}\in T}(\Lambda\tau)_{ij}=0$ for every $\tau$.
\item $\|\Lambda_O\|\le2$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part (1) is~\cite[Lemma~7.50]{BBMB}, where it is stated for the singular values of $\Lambda$. The vectors $(B_i^{\top}Au_i)_i$ lie in the kernel because $\langle Au_i,u_j\rangle+\langle u_i,Au_j\rangle=0$, and they form a $6$-dimensional space because the $u_i$ span $\R^4$; since $\ker\Lambda$ has dimension $6$, they form all of it. For (2), $\sum_T(\Lambda\tau)_{ij}=\sum_i\langle t_i,\sum_{j}u_j\rangle$, where $j$ runs over the contact neighbours of $i$. This equals $\sum_i\langle t_i,4u_i\rangle=0$, which is the constant stress of~\cite[Cor.~7.49]{BBMB}. For (3), the six roots orthogonal to $u_i$ are $\pm$ an orthonormal basis of $u_i^\perp$, so $\sum_{j\perp i}\langle t_i,u_j\rangle^2=2|t_i|^2$, and $\sum_O(\Lambda_O\tau)_{ij}^2\le2\sum_i\sum_{j\perp i}\langle t_i,u_j\rangle^2=4|\tau|^2$.
\end{proof}

By (1) and (2), a tilt with $\Lambda\tau\le0$ satisfies $\Lambda\tau=0$ and is an infinitesimal rotation: the normalised root system is infinitesimally jammed, as shown in~\cite[Prop.~3.3]{CJKT}. Lemma~\ref{lem:rigid} below is a quantitative form of this statement.

\subsection{The other centres}\label{ssec:hull}

Put $q_i=4y_i/|y_i|^2=2w_i/h_i$, the image of $y_i$ under inversion in the sphere of radius~$2$, and let
\[
J=\conv\{0,q_1,\dots,q_{24}\}
\]
be the \emph{inversion hull}.

\begin{lemma}[Inversion hull~\cite{BBMBd}]\label{lem:hull}
For centres $y\ne z$, both different from $0$, and $q_y=4y/|y|^2$,
\[
\frac{|z|^2}2-\langle q_y,z\rangle=\frac{(|z|^2-4)(|y|^2-4)+4(|y-z|^2-4)}{2|y|^2}\ \ge\ 0 .
\]
Consequently $V_0\supseteq P\cap J$ and
\[
\vol(V_0)\ \ge\ \mathcal F-\vol\bigl((P\cap B)\setminus J\bigr).
\]
\end{lemma}

\begin{proof}
Since $2\langle y,z\rangle=|y|^2+|z|^2-|y-z|^2$,
\[
2|y|^2\Bigl(\frac{|z|^2}2-\langle q_y,z\rangle\Bigr)=|y|^2|z|^2-4\bigl(|y|^2+|z|^2-|y-z|^2\bigr)=(|z|^2-4)(|y|^2-4)+4(|y-z|^2-4),
\]
and the three brackets are nonnegative by the packing condition. Hence, for every centre $z\notin\{0,y_1,\dots,y_{24}\}$, the closed half-space $\{x:\langle x,z\rangle\le|z|^2/2\}$ contains $0$ and every $q_i$, and therefore contains $J$. The cell $V_0$ is the intersection of $P$ with these half-spaces, so $V_0\supseteq P\cap J$ and $\vol(V_0)\ge\vol(P\cap J\cap B)=\mathcal F-\vol((P\cap B)\setminus J)$.
\end{proof}

\subsection{Gauge and rigidity}\label{ssec:rigid}

Choose, as in~\cite[Theorem~7.51]{BBMB}, a labelling and an $R\in O(4)$ that attain $d(W)$. Applying $R^{-1}$ to the packing changes neither the hypotheses nor the volume, so we may assume $R=I$. Then the identity minimises $R'\mapsto\sum_i|w_i-R'u_i|^2$ over $O(4)$. Put
\[
d_i=w_i-u_i,\qquad \|d\|=\Bigl(\sum_i|d_i|^2\Bigr)^{1/2}=d(W)\le\rho,\qquad n_i=\langle d_i,u_i\rangle,\qquad t_i=d_i-n_iu_i,
\]
let $\tau\in\R^{72}$ be the tilt with $B_i\tau_i=t_i$, and write $\xi=(\tau,\eta)\in\R^{72}\times\R^{24}$. For $\{i,j\}\in T\cup O$ put $u_{ij}=\langle w_i,w_j\rangle$, and for $\{i,j\}\in T$ put $\Delta u_{ij}=u_{ij}-\frac12$. Let $\bar d$ be a number with $\max_i|d_i|\le\|d\|\le\bar d<1$. At first $\bar d=\rho$, and Corollary~\ref{cor:boot} below replaces it by a much smaller value. Put
\[
\chi=\frac{2}{1+(1-\bar d^2)^{1/2}},\qquad \varphi=2\arcsin\frac{\bar d}2,\qquad \bar u=\tfrac12-\cos\bigl(\tfrac\pi3+2\varphi\bigr),\qquad \bar u_\perp=\sin2\varphi .
\]

\begin{lemma}\label{lem:gauge}
\begin{enumerate}
\item $\tau\perp\ker\Lambda$.
\item $n_i=-\frac12|d_i|^2$ and $|t_i|^2\le|d_i|^2\le\chi|t_i|^2$. Hence $|\tau|\le\|d\|\le\chi^{1/2}|\tau|$.
\item For $\{i,j\}\in T$ we have $\Delta u_{ij}=(\Lambda\tau)_{ij}+c_{ij}$ with $c_{ij}=\langle d_i,d_j\rangle-\frac14(|d_i|^2+|d_j|^2)$. For $\{i,j\}\in O$ we have $u_{ij}=(\Lambda_O\tau)_{ij}+\langle d_i,d_j\rangle$. Moreover
\[
\sum_{\{i,j\}\in T}\Delta u_{ij}=Q_d:=\sum_{\{i,j\}\in T}\langle d_i,d_j\rangle-2\|d\|^2 .
\]
\item $|c_{ij}|\le\frac34(|d_i|^2+|d_j|^2)$ and $(\sum_Tc_{ij}^2)^{1/2}\le3\bar d\|d\|$. With $Q_t(\tau)=\sum_T\langle t_i,t_j\rangle-2|\tau|^2$,
\[
|Q_d-Q_t(\tau)|\le\bigl(2\sqrt3\,\chi\bar d+\chi^2\bar d^2\bigr)|\tau|^2 .
\]
\item For $\{i,j\}\in T$,
\[
u_{ij}\ \le\ a(h_i,h_j)\ \le\ \tfrac12+\tfrac12(\eta_i+\eta_j),\qquad a(h,h')=\frac{h^2+h'^2-1}{2hh'} .
\]
\item If $2\varphi<\pi/6$, then $u_{ij}\ge\frac12-\bar u$ for $\{i,j\}\in T$, $|u_{ij}|\le\bar u_\perp$ for $\{i,j\}\in O$, and $u_{ij}<0$ for all other pairs.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For $A\in\mathfrak{so}(4)$ the derivative of $s\mapsto\sum_i|w_i-e^{sA}u_i|^2$ at $s=0$ is $-2\sum_i\langle u_i+d_i,Au_i\rangle=-2\sum_i\langle t_i,Au_i\rangle$, because $\langle u_i,Au_i\rangle=0$ and $d_i-t_i$ is a multiple of $u_i$. Minimality makes it vanish, so $\tau$ is orthogonal to every $(B_i^{\top}Au_i)_i$, and these span $\ker\Lambda$ by Lemma~\ref{lem:Lambda}.

(2) Expanding $|u_i+d_i|^2=1$ gives $|d_i|^2=-2n_i$. Hence $n_i^2+2n_i+|t_i|^2=0$, and since $\langle w_i,u_i\rangle=1+n_i=1-\frac12|d_i|^2>0$ (as $|d_i|\le\bar d<1$) we get $n_i=(1-|t_i|^2)^{1/2}-1$. So $|d_i|^2=2|t_i|^2/(1+(1-|t_i|^2)^{1/2})\le\chi|t_i|^2$, while $|d_i|^2=|t_i|^2+n_i^2\ge|t_i|^2$.

(3) For $\{i,j\}\in T$ we have $\langle u_i,d_j\rangle=\langle u_i,t_j\rangle+\frac12n_j=\langle u_i,t_j\rangle-\frac14|d_j|^2$, and expanding $\langle u_i+d_i,u_j+d_j\rangle$ gives the first identity. The second is the same expansion with $\langle u_i,u_j\rangle=0$. For the sum, the contact neighbours of $u_i$ sum to $4u_i$, so $\sum_T(\langle u_i,d_j\rangle+\langle d_i,u_j\rangle)=\sum_i\langle d_i,4u_i\rangle=4\sum_in_i=-2\|d\|^2$.

(4) The bound on $c_{ij}$ follows from $|\langle d_i,d_j\rangle|\le\frac12(|d_i|^2+|d_j|^2)$. Since each root lies in eight contact pairs, $\sum_Tc_{ij}^2\le\frac9{16}\sum_T(|d_i|^2+|d_j|^2)^2\le\frac98\sum_T(|d_i|^4+|d_j|^4)=9\sum_i|d_i|^4\le9\bar d^2\|d\|^2$. For the last bound write $d_i=t_i+n_iu_i$. For $\{i,j\}\in T$ this gives $\langle d_i,d_j\rangle=\langle t_i,t_j\rangle+n_j\langle t_i,u_j\rangle+n_i\langle u_i,t_j\rangle+\frac12n_in_j$, and $\|d\|^2=|\tau|^2+\sum_in_i^2$, so
\[
Q_d-Q_t(\tau)=\sum_T\bigl(n_j\langle t_i,u_j\rangle+n_i\langle u_i,t_j\rangle+\tfrac12n_in_j\bigr)-2\sum_in_i^2 .
\]
Here $|\langle t_i,u_j\rangle|=|\langle t_i,u_j-\frac12u_i\rangle|\le\frac{\sqrt3}2|t_i|$, $|n_i|\le\frac\chi2|t_i|^2$ and $|t_i|\le\bar d$. The cubic terms are therefore at most $\frac{\sqrt3\chi}4\bar d\sum_T(|t_i|^2+|t_j|^2)=2\sqrt3\chi\bar d|\tau|^2$. The quartic terms are at most $\frac{\chi^2}{16}\bar d^2\sum_T(|t_i|^2+|t_j|^2)+\frac{\chi^2}2\bar d^2|\tau|^2=\chi^2\bar d^2|\tau|^2$.

(5) The packing condition $|y_i-y_j|^2=4h_i^2+4h_j^2-8h_ih_ju_{ij}\ge4$ is $u_{ij}\le a(h_i,h_j)$. With $h=1+\eta$ a direct expansion gives
\[
\tfrac12(\eta_i+\eta_j)-\bigl(a(h_i,h_j)-\tfrac12\bigr)=\frac{\eta_i\eta_j(3+\eta_i+\eta_j)}{2(1+\eta_i)(1+\eta_j)}\ \ge\ 0 .
\]

(6) The angle between $w_i$ and $u_i$ is $2\arcsin(|d_i|/2)\le\varphi$. Angles between points of $S^3$ satisfy the triangle inequality, so the angle between $w_i$ and $w_j$ differs by at most $2\varphi$ from the angle between $u_i$ and $u_j$. This angle is $\pi/3$ on $T$, $\pi/2$ on $O$ and at least $2\pi/3$ otherwise. Since $2\varphi<\pi/6$, this gives the three bounds.
\end{proof}

The next lemma is the rigidity argument of~\cite[Theorem~7.51]{BBMB}, carried out with slack as in~\cite{BBMBd}: the contact inner products may exceed $\frac12$ by the pushes.

\begin{lemma}[computer-assisted]\label{lem:rigid}
Let $C_r$ be the supremum of $|\tau'|$ over all $\tau'\perp\ker\Lambda$ and $\eta'\in\R^{24}$ such that $\eta'\ge0$, $\sum_i\eta'_i=1$, and $(\Lambda\tau')_{ij}\le\frac12(\eta'_i+\eta'_j)$ for all $\{i,j\}\in T$. Then $C_r$ is finite, and $C_r^2\le\frac{191}{100}$. In the setting of Lemma~\ref{lem:gauge},
\[
|\tau|\ \le\ C_r\bigl(s+\tfrac32\|d\|^2\bigr).
\]
If moreover $|\tau|\le\bar t$ and $\beta:=\frac32C_r\chi\bar t<1$, then $|\tau|\le C_rs/(1-\beta)$.
\end{lemma}

\begin{proof}
First, $C_r\le8$. Let $(\tau',\eta')$ be admissible. Since each root lies in eight contact pairs, $\sum_T(\Lambda\tau')^+_{ij}\le\frac12\sum_T(\eta'_i+\eta'_j)=4$. By Lemma~\ref{lem:Lambda}(2) the entries of $\Lambda\tau'$ sum to $0$, so $\|\Lambda\tau'\|_1=2\sum_T(\Lambda\tau')^+_{ij}\le8$. By Lemma~\ref{lem:Lambda}(1), $|\tau'|\le|\Lambda\tau'|\le\|\Lambda\tau'\|_1\le8$.

The bound $C_r^2\le\frac{191}{100}$ comes from an identity
\[
\tfrac{191}{100}\Bigl(\sum_i\eta'_i\Bigr)^2-|\tau'_\perp|^2=\xi'^{\top}N_0\xi'+\sum_{k,l}(M_0)_{kl}\,\ell_k(\xi')\,\ell_l(\xi')\qquad\text{for all }\xi'=(\tau',\eta'),
\]
where $\tau'_\perp$ is the component of $\tau'$ orthogonal to $\ker\Lambda$ and $\ell_1,\dots,\ell_{120}$ are the linear forms $\eta'_i$ and $\frac12(\eta'_i+\eta'_j)-(\Lambda\tau')_{ij}$ for $\{i,j\}\in T$. The matrix $M_0$ is symmetric with nonnegative rational entries, and $N_0$ is positive semidefinite (Table~\ref{tab:verif}). On admissible $(\tau',\eta')$ every $\ell_k$ is nonnegative, so $|\tau'|^2\le\frac{191}{100}$.

By Lemma~\ref{lem:gauge}(3)--(5), $(\Lambda\tau)_{ij}=\Delta u_{ij}-c_{ij}\le\frac12(\eta_i+\eta_j)+\frac34(|d_i|^2+|d_j|^2)$ on $T$. So $\eta'_i:=\eta_i+\frac32|d_i|^2\ge0$ satisfies $(\Lambda\tau)_{ij}\le\frac12(\eta'_i+\eta'_j)$, and $\tau\perp\ker\Lambda$ by Lemma~\ref{lem:gauge}(1). If $\sum_i\eta'_i>0$, scaling gives $|\tau|\le C_r\sum_i\eta'_i=C_r(s+\frac32\|d\|^2)$. If $\sum_i\eta'_i=0$, then $\Lambda\tau\le0$ with entries summing to $0$, so $\Lambda\tau=0$ and $\tau=0$. Finally $\|d\|^2\le\chi|\tau|^2\le\chi\bar t|\tau|$, so $|\tau|\le C_rs+\beta|\tau|$.
\end{proof}

Iterating Lemma~\ref{lem:rigid} improves the bound $\bar d$.

\begin{corollary}\label{cor:boot}
Let $D_0=\rho$, and for $n\ge0$ let $\chi_n=2/(1+(1-D_n^2)^{1/2})$, $\beta_n=\frac32C_r\chi_nD_n$ and
\[
D_{n+1}=\min\Bigl(D_n,\ \chi_n^{1/2}\,\frac{C_r\,\sigma/2}{1-\beta_n}\Bigr).
\]
If $\beta_0<1$, then for every $n$ we have $\|d\|\le D_n$, hence $\max_i|d_i|\le D_n$, and
\[
|\tau|\ \le\ C_r''\,s\ \le\ \tau_{\max}:=C_r''\,\sigma/2,\qquad C_r''=\frac{C_r}{1-\beta_n} .
\]
\end{corollary}

\begin{proof}
By induction on $n$. If $\|d\|\le D_n$, then $|\tau|\le\|d\|\le D_n$, so Lemma~\ref{lem:rigid} applies with $\bar d=\bar t=D_n$ and $\beta=\beta_n\le\beta_0<1$. It gives $|\tau|\le C_rs/(1-\beta_n)\le C_r(\sigma/2)/(1-\beta_n)$, and then $\|d\|\le\chi_n^{1/2}|\tau|\le D_{n+1}$ by Lemma~\ref{lem:gauge}(2).
\end{proof}

We write $D_{\rm eff}$ for the value of $D_n$ used below (the computation of Section~\ref{ssec:assembly} takes $D_{\rm eff}=D_{12}$). From now on $\bar d=D_{\rm eff}$, the quantities $\chi,\varphi,\bar u,\bar u_\perp$ are computed from it, and we assume $2\varphi<\pi/6$, so that Lemma~\ref{lem:gauge}(6) applies. At $\rho=\tfrac25$ the first step has $\beta_0=0.8653\ldots$, and at the main row the iteration gives the value $D_{\rm eff}$ of Table~\ref{tab:pairs}.

\subsection{The truncated volume of \texorpdfstring{$P$}{P}}\label{ssec:decomp}

For heights $h_1,\dots,h_m\ge1$ and unit vectors $w_1,\dots,w_m$ with Gram entries $u_{ab}$, the volume of
\[
\{x:\ |x|<\sqrt2,\ \langle x,w_a\rangle>h_a\ \text{for } a=1,\dots,m\}
\]
depends only on the $h_a$ and the $u_{ab}$. For $m=1,2,3$ we denote it by $S(h_1)$, $\Pi(h_1,h_2;u_{12})$ and $\Theta(h_1,h_2,h_3;u_{12},u_{13},u_{23})$. Thus $S(h_i)=\vol(K_{y_i})$, and at $h=1$ these are the functions $\omega_1,\omega_2,\omega_3$ of Section~\ref{sec:trunc}. Define
\[
\Phi(h,u_T)=2\pi^2-\sum_iS(h_i)+\sum_{\{i,j\}\in T}\Pi(h_i,h_j;u_{ij})-\sum_{\{a,b,c\}}\Theta(h_a,h_b,h_c;u_{ab},u_{ac},u_{bc}),
\]
the last sum over the $96$ contact triangles. This is a function of the $24$ heights and the $96$ contact inner products. At $\zeta_0=(h=1,\ u_T=\frac12)$ it equals $\Tt(D_4)=8$, by Lemma~\ref{lem:D4}.

The next lemma describes two half-spaces in a frame adapted to them.

\begin{lemma}\label{lem:pair}
Let $w,w'$ be unit vectors with $u=\langle w,w'\rangle\in(-1,1)$, and let $h,h'\ge1$. Put $\alpha=((1+u)/2)^{1/2}$, $\alpha'=((1-u)/2)^{1/2}$, $p=(w+w')/(2\alpha)$, $n=(w-w')/(2\alpha')$, $\hat h=\frac12(h+h')$, $\check h=(h-h')/(2\alpha')$, $\hat c=\hat h/\alpha$ and $\hat g=\sqrt2-\hat c$. Then $p,n$ are orthonormal, and $\langle x,w\rangle>h$ and $\langle x,w'\rangle>h'$ hold if and only if $\alpha\langle x,p\rangle>\hat h+\alpha'|\langle x,n\rangle-\check h|$. If some $x$ with $|x|<\sqrt2$ satisfies both, then $\hat g>0$, $u>0$ and $\hat g\le u/\sqrt2$, and every such $x$ satisfies
\[
\hat c<\langle x,p\rangle<\sqrt2,\qquad |\langle x,n\rangle-\check h|<\frac{\alpha}{\alpha'}\bigl(\langle x,p\rangle-\hat c\bigr),\qquad |x-\sqrt2p|^2<(2-\hat c^2)+\hat g^2 .
\]
\end{lemma}

\begin{proof}
We have $w=\alpha p+\alpha'n$ and $w'=\alpha p-\alpha'n$. The two inequalities read $\alpha\langle x,p\rangle>h-\alpha'\langle x,n\rangle$ and $\alpha\langle x,p\rangle>h'+\alpha'\langle x,n\rangle$, and the larger right-hand side is $\hat h+\alpha'|\langle x,n\rangle-\check h|$. This gives $\langle x,p\rangle>\hat c$ and the bound on $\langle x,n\rangle-\check h$, and $\langle x,p\rangle\le|x|<\sqrt2$. Next, $|x-\sqrt2p|^2=(|x|^2-\langle x,p\rangle^2)+(\sqrt2-\langle x,p\rangle)^2<(2-\hat c^2)+\hat g^2$. Since $h,h'\ge1$ we have $\hat c\ge1/\alpha=(2/(1+u))^{1/2}$, so $\hat c<\sqrt2$ forces $u>0$, and $\hat g\le\sqrt2(1-(1+u)^{-1/2})\le u/\sqrt2$.
\end{proof}

For $x\in B$ let $A(x)=\{i:\ x\in K_{y_i}\}$, and put
\[
c_0=\Bigl(\frac{2}{1+\bar u_\perp}\Bigr)^{1/2},\qquad \zeta_O=\bigl((2-c_0^2)+(\sqrt2-c_0)^2\bigr)^{1/2}+4\bar d .
\]

\begin{lemma}\label{lem:activity}
Suppose $\zeta_O\le1-\sqrt2\,\bar d$, and let $x\in B$. Either any two elements of $A(x)$ form a contact pair, and then $A(x)$ has at most three elements, or $A(x)\subseteq N(k)$ for some $k$.
\end{lemma}

\begin{proof}
Let $x\in K_{y_i}\cap K_{y_j}$ with $\{i,j\}\notin T$. By Lemma~\ref{lem:pair}, $u_{ij}>0$, so $\{i,j\}\in O$ by Lemma~\ref{lem:gauge}(6). Let $k$ be the vertex with $\{i,j\}\subseteq N(k)$, so that $u_i+u_j=\sqrt2\,v_k$. Lemma~\ref{lem:pair} gives $|x-\sqrt2p|<((2-\hat c^2)+\hat g^2)^{1/2}$, and $\hat c\ge(2/(1+u_{ij}))^{1/2}\ge c_0$. The right-hand side decreases in $\hat c$, so it is at most $((2-c_0^2)+(\sqrt2-c_0)^2)^{1/2}$. Since $|(w_i+w_j)-(u_i+u_j)|\le2\bar d$ and $|u_i+u_j|=\sqrt2$, and $|a/|a|-b/|b||\le2|a-b|/|b|$ for nonzero vectors, we get $|p-v_k|\le2\sqrt2\,\bar d$. Hence $|x-\sqrt2v_k|<\zeta_O$. If also $x\in K_{y_l}$, then
\[
1\le h_l<\langle x,w_l\rangle\le\sqrt2\langle v_k,w_l\rangle+\zeta_O\le\sqrt2\langle v_k,u_l\rangle+\sqrt2\,\bar d+\zeta_O ,
\]
so $\langle v_k,u_l\rangle>0$. Hence $\langle v_k,u_l\rangle=1/\sqrt2$, that is, $l\in N(k)$. So $A(x)\subseteq N(k)$ as soon as $A(x)$ contains a pair outside $T$. Otherwise its elements are pairwise in contact, and there are at most three of them.
\end{proof}

\begin{lemma}\label{lem:decomp}
Suppose $\zeta_O\le1-\sqrt2\,\bar d$ and $64\bar d^2<1$. Then $\mathcal F=\Phi(h,u_T)+\mathcal N$, where
\[
\mathcal N=\int_B\nu(A(x))\,dx,\qquad \nu(A)=[A=\emptyset]-1+|A|-e_T(A)+t_T(A),
\]
and $e_T(A)$, $t_T(A)$ are the numbers of contact pairs and contact triangles contained in $A$. The function $\nu(A(x))$ takes values in $\{-1,0,1\}$, and it equals $-1$ exactly when $A(x)$ is a square. Moreover
\[
\mathcal N\ \ge\ -\sum_{Q}\vol\Bigl(\bigcap_{a\in Q}K_{y_a}\Bigr)\ \ge\ -A_{\rm sq}|\tau|^2,
\]
the sum over the $72$ squares $Q$, where $A_{\rm sq}=\frac12k_{\rm sq}\,\bar g^{3/2}(2+\sqrt3\,\bar d\chi^{1/2})^2$ with
\[
k_{\rm sq}=\frac{32}{15}\,2^{3/4}\,\frac{1+\bar u_\perp}{1-\bar u_\perp}\,(1-64\bar d^2)^{-1/2},\qquad \bar g=\bar u_\perp/\sqrt2 .
\]
\end{lemma}

\begin{proof}
Up to a null set, $P\cap B=\{x\in B:A(x)=\emptyset\}$. The numbers $S(h_i)$, $\Pi(h_i,h_j;u_{ij})$ and $\Theta(\dots)$ are the volumes of the caps $K_{y_i}$ and of their intersections, so $\sum_iS(h_i)=\int_B|A(x)|\,dx$, $\sum_T\Pi=\int_Be_T(A(x))\,dx$ and $\sum\Theta=\int_Bt_T(A(x))\,dx$. With $\vol(B)=2\pi^2$ this gives $\mathcal F-\Phi=\mathcal N$. By Lemma~\ref{lem:activity}, $A(x)$ is a set of at most three pairwise contacts, where $\nu=0$, or lies in some $N(k)$. In $N(k)$ the contact pairs are the twelve edges of an octahedron, the orthogonal pairs its three diagonals and the contact triangles its eight faces. A subset without a diagonal lies in a face, where $\nu=0$. For subsets containing a diagonal we have $\nu=1$ for $|A|=2$ and $\nu=0$ for $|A|=3$. For $|A|=4$, $\nu=-1$ for two diagonals, which is a square, and $\nu=0$ for one diagonal together with one vertex of each other diagonal. Finally $\nu=0$ for $|A|=5$ and $\nu=1$ for $|A|=6$. This proves the statement about $\nu$, and with it the first inequality. The second is proved in Appendix~\ref{app:square}.
\end{proof}

\subsection{The smooth part}\label{ssec:smooth}

By the symmetry of $D_4$, the first partial derivatives of $\Phi$ at $\zeta_0$ are $g_h=\partial\Phi/\partial h_i$ and $g_u=\partial\Phi/\partial u_{ij}$, the same for all $i$ and all $\{i,j\}\in T$. Write $\Phi_{hh},\Phi_{hu},\Phi_{uu}$ for the blocks of the Hessian $D^2\Phi(\zeta_0)$, and define the quadratic form
\[
\widetilde\Hs(\xi,\xi)=2g_u\,Q_t(\tau)+D^2\Phi(\zeta_0)\bigl[(\eta,\Lambda\tau)\bigr]^2,\qquad \xi=(\tau,\eta)\in\R^{72}\times\R^{24},
\]
with $Q_t$ as in Lemma~\ref{lem:gauge}(4). By Lemma~\ref{lem:gauge}(3), $\frac12\widetilde\Hs(\xi,\xi)$ is the second-order part of $\xi\mapsto\Phi(h,u_T)$. Let $M_\sigma$ be the $24\times72$ matrix with $(M_\sigma\tau)_k=\sigma_k(\tau):=\sum_{j=1}^3(\Lambda_O\tau)_{a_{kj}a'_{kj}}$, the sum of the first-order changes of the three orthogonal inner products at the vertex $v_k$. Let $E$ be the $24\times24$ matrix with $E_{kb}=1$ if $b\in N(k)$ and $E_{kb}=0$ otherwise.

\begin{lemma}[computer-assisted]\label{lem:deriv}
\begin{enumerate}
\item $|g_h-\frac43|\le10^{-22}$ and $|g_u-\frac14|\le10^{-22}$. The entries of $\Phi_{hh}$, $\Phi_{hu}$ and $\Phi_{uu}$ differ by at most $10^{-22}$ from those of the rational matrices $\Phi_{hh}^0$, $\Phi_{hu}^0$ and $\Phi_{uu}^0$ given by $(\Phi_{hh}^0)_{kk}=-4$, $(\Phi_{hh}^0)_{kl}=1$ if $\{k,l\}\in T$ and $0$ for the other $k\ne l$, $(\Phi_{hu}^0)_{k,ij}=-1$ if $k\in\{i,j\}$, $\frac13$ if $\{i,j,k\}$ is a contact triangle and $0$ otherwise, and $(\Phi_{uu}^0)_{ee}=1$, $(\Phi_{uu}^0)_{ef}=-\frac16$ if the distinct contact pairs $e,f$ lie in a common contact triangle and $0$ otherwise. Moreover $\|\Phi_{hu}^0\|=4$ and $0\preceq\Phi_{uu}^0\preceq\frac32I$.
\item Let $D^2\Phi^0$ be the symmetric matrix with blocks $\Phi_{hh}^0,\Phi_{hu}^0,\Phi_{uu}^0$, and define the quadratic form $\Hs(\xi,\xi)=\frac12Q_t(\tau)+D^2\Phi^0\bigl[(\eta,\Lambda\tau)\bigr]^2$. Then $\|\widetilde\Hs-\Hs\|\le1.3\cdot10^{-20}$, and the blocks of $\Hs$ satisfy:
\begin{enumerate}
\item $0\preceq\Hs_{\tau\tau}$, with largest eigenvalue $\frac53$;
\item $\Hs_{\eta\tau}$ vanishes on $\ker\Hs_{\tau\tau}$; hence $L:=\Hs_{\tau\tau}^+\Hs_{\tau\eta}$ satisfies $\Hs_{\tau\tau}L=\Hs_{\tau\eta}$, and $\|L\|^2=12$;
\item the Schur complement $Z=\Hs_{\eta\eta}-\Hs_{\tau\eta}^{\top}L$ satisfies $Z\succeq-8I$;
\item $9\,\Hs_{\tau\tau}-M_\sigma^{\top}M_\sigma\succeq0$ and $\|E+M_\sigma L\|=6$.
\end{enumerate}
\end{enumerate}
\end{lemma}

The blocks of $\Hs$, the pseudo-inverse in (2)(b) and the matrices $M_\sigma$, $L$ are taken in the orthonormal coordinates $\tau\in\R^{72}$, $\eta\in\R^{24}$ (cf.\ Section~\ref{ssec:roots}). The form $\Hs$ is the Hessian at $\xi=0$ of the volume of $P$ (Table~\ref{tab:verif}). The draft~\cite{BBMBd} also computes this Hessian at the 24-cell. Part (2)(b) gives, for $\tau'=\tau+L\eta$,
\begin{equation}\label{eq:schur}
\Hs(\xi,\xi)=\tau'^{\top}\Hs_{\tau\tau}\tau'+\eta^{\top}Z\eta\ \ge\ \tau'^{\top}\Hs_{\tau\tau}\tau'-8|\eta|^2 .
\end{equation}
So the quadratic part of the expansion is bounded below by $-4|\eta|^2\ge-4\bar\eta s$. The tilts do not enter at first order: the first-order term in $u_T$ is $g_u\sum_T\Delta u_{ij}=g_uQ_d$, which is of second order by Lemma~\ref{lem:gauge}(3); this is where the constant stress enters.

Let $\varepsilon_0=10^{-20}$. For $b_e,b_u>0$ let $\mathbf B(b_e,b_u)$ be the box of heights $h_a\in[1,1+b_e]$ and inner products $u_{ab}\in[\frac12-b_u,\frac12+b_e]$.

\begin{lemma}[computer-assisted]\label{lem:remainder}
Suppose that $\bar\eta\le b_e$ and $\bar u\le b_u$ for one of the boxes $\mathbf B_m=\mathbf B(m/100,m/50)$, $m=1,\dots,5$. Then
\[
\Phi(h,u_T)-8-\bigl(\tfrac43-\varepsilon_0\bigr)s-\tfrac12\Hs(\xi,\xi)\ \ge\ -A_e^{(3)}|\eta|^2-A_t^{(3)}|\tau|^2 ,
\]
with the constants $A_e^{(3)},A_t^{(3)}$ of Appendix~\ref{app:remainder}, which depend on $\bar\eta$, $\bar d$, a weight $\kappa_1>0$ and bounds for the third partial derivatives of $\Pi$ and $\Theta$ on the box.
\end{lemma}

The proof is in Appendix~\ref{app:remainder}, which also describes how the bounds on the third derivatives are obtained. The certification of Theorem~\ref{thm:local} leaves some room in these inputs: it still succeeds if all bounds on third derivatives are multiplied by $4.09$, or if only $C_r\le1.444$ is used in place of $C_r^2\le\frac{191}{100}$.

\subsection{The hull deficit}\label{ssec:deficit}

The cell can lose volume only near the $24$ points $\sqrt2\,v_k$, where $J_0$ touches the sphere $|x|=\sqrt2$. There the hull $J$ is close to the facet $\conv\{2u_b:b\in N(k)\}$ of $J_0$. Put $e_{kj}=\eta_{a_{kj}}+\eta_{a'_{kj}}$. To first order, the part of $(P\cap B)\setminus J$ near $\sqrt2\,v_k$ is empty unless $e_{kj}>u_{a_{kj}a'_{kj}}$ for $j=1,2,3$, and its depth and its widths in the directions $f_{kj}$ are bounded by these excesses. So its volume is of fourth order~\cite{BBMBd}.

\begin{lemma}\label{lem:deficit}
Let $\kappa_2,\kappa_3>0$, and suppose that the region condition~\eqref{eq:region} of Appendix~\ref{app:hull} holds at every step of the iteration described there. Then, with $\tau'=\tau+L\eta$,
\[
\vol\bigl((P\cap B)\setminus J\bigr)\ \le\ A_\sigma\sum_{k=1}^{24}\sigma_k(\tau')^2+A_e^{\rm h}|\eta|^2+A_t^{\rm h}|\tau|^2 ,
\]
where $A_\sigma,A_e^{\rm h},A_t^{\rm h}$ are given by~\eqref{eq:hullconst} in terms of $\bar\eta$, $\bar d$, $\kappa_2$ and $\kappa_3$.
\end{lemma}

The proof is in Appendix~\ref{app:hull}. By Lemma~\ref{lem:deriv}(2)(d), $\sum_k\sigma_k(\tau')^2=|M_\sigma\tau'|^2\le9\,\tau'^{\top}\Hs_{\tau\tau}\tau'$. So the first term is absorbed by the nonnegative term in~\eqref{eq:schur} when $9A_\sigma\le\frac12$.

\subsection{Proof of \texorpdfstring{Theorem~\ref{thm:local}}{Theorem 1.2}}\label{ssec:assembly}

Let $\kappa_1,\kappa_2,\kappa_3,\kappa_4>0$ be weights. We use the following conditions on $(\rho,\sigma)$, with $\bar d=D_{\rm eff}$:
\begin{enumerate}
\item[(C1)] $\beta_0<1$ in Corollary~\ref{cor:boot};
\item[(C2)] $2\varphi<\pi/6$;
\item[(C3)] $\zeta_O\le1-\sqrt2\,\bar d$, $64\bar d^2<1$, and $\varepsilon_q<\sqrt2$, where $\varepsilon_q=2\bar\eta/(1+\bar\eta)+2\bar d$;
\item[(C4)] $\bar\eta\le b_e$ and $\bar u\le b_u$ for one of the boxes $\mathbf B_m$;
\item[(C5)] the region condition~\eqref{eq:region} at every step of the iteration of Appendix~\ref{app:hull};
\item[(C6)] $\Gamma>0$, where $\Gamma$ is defined in~\eqref{eq:Gamma} below.
\end{enumerate}

By Lemma~\ref{lem:hull}, $\vol(V_0)\ge\mathcal F-\vol((P\cap B)\setminus J)$. By Lemma~\ref{lem:decomp}, $\mathcal F\ge\Phi-A_{\rm sq}|\tau|^2$. Lemma~\ref{lem:remainder}, inequality~\eqref{eq:schur} and Lemma~\ref{lem:deficit} then give
\[
\vol(V_0)-8\ \ge\ \bigl(\tfrac43-\varepsilon_0\bigr)s+\bigl(\tfrac12-9A_\sigma\bigr)\tau'^{\top}\Hs_{\tau\tau}\tau'-(4+A_e)|\eta|^2-A_t|\tau|^2 ,
\]
with $A_e=A_e^{(3)}+A_e^{\rm h}$ and $A_t=A_t^{(3)}+A_{\rm sq}+A_t^{\rm h}$. If $9A_\sigma\le\frac12$, the middle term is nonnegative and we drop it. Otherwise we use $\Hs_{\tau\tau}\preceq\frac53I$ and $|\tau'|^2\le(1+\kappa_4)|\tau|^2+(1+\kappa_4^{-1})\|L\|^2|\eta|^2$ with $\|L\|^2=12$, and add $(9A_\sigma-\frac12)\frac53(1+\kappa_4)$ to $A_t$ and $(9A_\sigma-\frac12)\frac53(1+\kappa_4^{-1})\cdot12$ to $A_e$. Finally $|\eta|^2\le\bar\eta s$, and $|\tau|^2\le\tau_{\max}C_r''s$ by Corollary~\ref{cor:boot}. Hence
\begin{equation}\label{eq:Gamma}
\vol(V_0)-8\ \ge\ \Gamma s,\qquad \Gamma=\tfrac43-\varepsilon_0-(4+A_e)\,\bar\eta-A_t\,\tau_{\max}C_r'' .
\end{equation}

All quantities in (C1)--(C6) are explicit. They were evaluated, together with the choice between the two cases for $9A_\sigma$, using $C_r=(191/100)^{1/2}$, the third-derivative bounds of Lemma~\ref{lem:remainder} and $300$ steps of the iteration of Appendix~\ref{app:hull} (Table~\ref{tab:verif}). At the main row the computation gives $\Gamma\ge0.2437$ (Table~\ref{tab:mainrow}), which proves the inequality of Theorem~\ref{thm:local}. Every row of Table~\ref{tab:pairs} gives a theorem of the same form; for instance, $d(W)\le\frac9{20}$ and $\sum_i\delta_i\le\frac1{125}$ imply $\vol(V_0)\ge8+1.3111\,s$. At the main row the depth bound $\hat\Delta$ of Appendix~\ref{app:hull} keeps its starting value $\varepsilon_q$; the iteration there improves only $\bar Y$ and $\tilde Y$.

\begin{table}[ht]
\caption{Certified pairs $(\rho,\sigma)$: with the weights and box listed, conditions (C1)--(C6) hold, and $\vol(V_0)\ge8+\Gamma s$ whenever $d(W)\le\rho$ and $\sum_i\delta_i\le\sigma$. The column $\Gamma$ gives the certified lower bound rounded down to four decimals, and the column $D_{\rm eff}$ the certified upper bound rounded up to six decimals.}\label{tab:pairs}
\small
\begin{tabular}{llllll}
\toprule
$\rho$ & $\sigma$ & $\Gamma\ge$ & $D_{\rm eff}$ & $(\kappa_1,\kappa_2,\kappa_3,\kappa_4)$ & box\\
\midrule
$2/5$ & $1/125$ & $1.3111$ & $0.005593$ & $(1,8,1,\frac12)$ & $\mathbf B_1$\\
$9/20$ & $1/125$ & $1.3111$ & $0.005593$ & $(1,8,1,\frac12)$ & $\mathbf B_1$\\
$2/5$ & $1/50$ & $1.1951$ & $0.014242$ & $(\frac12,4,4,\frac12)$ & $\mathbf B_2$\\
$2/5$ & $1/40$ & $0.9535$ & $0.017944$ & $(\frac12,2,4,\frac12)$ & $\mathbf B_2$\\
$2/5$ & $3/100$ & $0.2437$ & $0.021709$ & $(\frac12,2,4,2)$ & $\mathbf B_2$\\
$2/5$ & $31/1000$ & $0.0026$ & $0.022470$ & $(\frac12,2,4,2)$ & $\mathbf B_2$\\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\caption{The budget of~\eqref{eq:Gamma} at the main row of Table~\ref{tab:pairs}, with the weights $(\frac12,2,4,2)$ and the box $\mathbf B_2$, per unit of $s$. The losses are rounded as shown, and $\Gamma$ is rounded down. They follow, as in Section~\ref{ssec:assembly}, from the constants recorded for the main row in the supplement~\cite{supp}.}\label{tab:mainrow}
\small
\begin{tabular}{L{10.4cm}l}
\toprule
term & per unit of $s$\\
\midrule
first-order gain (Lemma~\ref{lem:remainder}) & $\frac43-\varepsilon_0$\\
hull deficit (Lemma~\ref{lem:deficit}), including the term added because $9A_\sigma>\frac12$ & $-0.94$\\
other losses: third-order remainder (Lemma~\ref{lem:remainder}), quadratic part~\eqref{eq:schur}, square overlaps (Lemma~\ref{lem:decomp}) & $-0.15$\\
total loss, using $|\tau|^2\le\tau_{\max}C_r''s$ (Corollary~\ref{cor:boot}) & $-1.0896$\\
$\Gamma$ & $0.243742$\\
\bottomrule
\end{tabular}
\end{table}

\emph{Equality.} If $s>0$, then $\vol(V_0)-8\ge\Gamma s>0$. If $s=0$, Corollary~\ref{cor:boot} gives $|\tau|\le C_r''s=0$, so $t_i=0$, $d_i=0$ and $y_i=2u_i$ for all $i$, in the labelling and frame fixed in Section~\ref{ssec:rigid}. Then $q_i=2u_i$ and $J=J_0$, and $P=\{x:\langle x,u_i\rangle\le1\}$ is the regular 24-cell with vertices $\sqrt2\,v_k$. These satisfy $\langle\sqrt2v_k,v_{k'}\rangle\le\sqrt2$, so $P\subseteq J_0$. By Lemma~\ref{lem:hull}, $V_0\supseteq P\cap J=P$, and $V_0\subseteq P$, so $V_0=P$ and $\vol(V_0)=8$. The same argument shows that $\vol(V_0)=8$ whenever $\{y_1,\dots,y_{24}\}=2R\{u_1,\dots,u_{24}\}$ for some $R\in O(4)$. This completes the proof of Theorem~\ref{thm:local}. \qed

\begin{remark}[Effective size and nearest centres]\label{rem:effective}
We prove the claims made after Theorem~\ref{thm:local}. Corollary~\ref{cor:boot} gives $d(W)=\|d\|\le D_{\rm eff}<0.021709$, so no $24$ centres of a packing containing $0$ with $d(W)$ between this value and $\frac25$ have $\sum_i\delta_i\le\tfrac3{100}$. The hypothesis $d(W)\le\frac25$ gives the starting value $D_0=\frac25$ of the iteration of Corollary~\ref{cor:boot}, for which condition (C1) is checked.

Next, every centre $z\notin\{0,y_1,\dots,y_{24}\}$ satisfies $|z|>2.72$. Indeed, the 24-cell $\{x:\langle x,u_i\rangle\le1\}$ has circumradius $\sqrt2$, so $\langle z,u_i\rangle\ge|z|/\sqrt2$ for some $i$, and then $|z-2u_i|^2\le|z|^2-2\sqrt2|z|+4=(|z|-\sqrt2)^2+2$. In the frame of Section~\ref{ssec:rigid}, $|y_i-2u_i|\le2\eta_i+2|d_i|<0.0735$, so $|z-2u_i|>2-0.0735$ by the packing condition. Since $|z|\ge2$, this gives $(|z|-\sqrt2)^2>1.9265^2-2>1.7114$ and $|z|>2.72$. So $y_1,\dots,y_{24}$ are the $24$ centres nearest to $0$, and the only centres within distance $\sqrt6$.
\end{remark}

\begin{remark}[Sharpness]\label{rem:sharp}
The coefficient $\frac43$ is $g_h$, and it cannot be improved. Let the packing consist of $0$ and the centres $2u_i$, except that $y_1=2(1+\eta)u_1$ with $0<\eta<1$; this is a packing, and $d(W)=0$. The cell is the 24-cell with one facet moved from $\langle x,u_1\rangle=1$ to $\langle x,u_1\rangle=1+\eta$. The hyperplanes of the eight neighbouring facets pass through $2u_1$, and the pyramid over the facet with apex $2u_1$ has height $1$, like the pyramid with apex $0$, so its volume is $8/24=\frac13$. The cell gains the part of this pyramid at height at most $\eta$, so $\vol(V_0)=8+\frac13(1-(1-\eta)^4)$, and $(\vol(V_0)-8)/s=(1-(1-\eta)^4)/(3\eta)<\frac43$ (this example is also in~\cite{BBMBd}). For the largest push allowed by Theorem~\ref{thm:local}, $\eta=\tfrac3{200}$, the ratio equals $1.3036\ldots$, slightly less than $\frac43$. Numerically, configurations with exact rational coordinates sampled at the corner of the region of Theorem~\ref{thm:local}, including extreme tilts and further centres, never give a smaller exact ratio than this single push~\cite{supp}. The certified constant is far below these values.
\end{remark}

\begin{remark}[Limits of the method]\label{rem:limits}
In $\sigma$, the method is limited by the second-order terms of the hull deficit: at $\rho=\frac25$ the certified constant falls to $0.0026$ at $\sigma=\frac{31}{1000}$, and with the weights $(\frac12,2,8,2)$ the computation gives a negative lower bound for $\Gamma$ at $\sigma=\frac1{25}$. In $\rho$, the method is limited by the first step of the rigidity iteration: (C1) fails at $(\frac{23}{50},\frac1{125})$, and at $(\frac9{20},\frac1{50})$ the iteration of Corollary~\ref{cor:boot} does not reduce $D_n$ below $\frac9{20}$, so (C2) fails.
\end{remark}

\section{Verification}\label{sec:lean}

Table~\ref{tab:verif} lists, for the results behind Theorems~\ref{thm:main} and~\ref{thm:local}, how each is checked and what is formalised in Lean. The computations are done by the programs of the supplement~\cite{supp}. Unless ball or interval arithmetic~\cite{Arb} is stated, they are exact, in rational or in modular arithmetic. A comparison made in ball or interval arithmetic holds for every point of the balls or intervals involved.

Parts of Sections~\ref{sec:trunc}--\ref{sec:proof} and of Section~\ref{sec:local} are formalised in Lean~4 with Mathlib. A theorem is \emph{kernel-checked} if its only axioms are the three standard ones of Lean, so that every step has been checked by Lean's kernel. It is \emph{native} if some finite computations are evaluated by compiled code, which adds the Lean compiler, its runtime and the compiled libraries to the trusted base. In the formal statements, space is $\R^4$ with Lebesgue measure, half-spaces and the ball $B$ are open as in Section~\ref{sec:trunc}, and a packing is any set of points, possibly infinite, at mutual distance at least~$2$. For the arithmetic of the certificate, the kernel works on a copy of the certificate in Lean, whose agreement with the deposited certificate is verified by independent programs outside Lean. For Theorem~\ref{thm:cert}, native evaluation shows that each row of the certificate is the value at its sample point of a row function built by a Lean reimplementation of the zonal assembly of~\cite{LLdMK}, and that the triple row functions are invariant under relabelling, as the invariant sample sets require. The versions of Theorems~\ref{thm:cert} and~\ref{thm:main} specialised to the certificate make two assumptions on the certificate:
\begin{enumerate}
\item[(H1)] inequality~\eqref{eq:psd} holds, for every kissing configuration, for the kernel that the $60$ kernel blocks of the certificate define through the zonal functions of the reimplementation;
\item[(H2)] the row function of the quadruple piece, an explicit polynomial in the six inner products, is invariant under the relabellings of the four points.
\end{enumerate}
Hypothesis (H1) contains the positivity theorem of~\cite{LLdMK}, the faithfulness of the reimplementation to the construction there, and the correctness of the zonal entries, which agree with those computed by the code of~\cite{LLdMK}. The formal proof of Theorem~\ref{thm:local} assumes, for every packing and centres $y_1,\dots,y_{24}$ as in the theorem with $c=0$, and in (h1)--(h4) for every labelling and $R$ as in (h0), with certified upper bounds for the constants of the main row:
\begin{enumerate}
\item[(h0)] a labelling and an $R\in O(4)$ attaining $d(W)$ exist, which follows from the compactness of $O(4)$;
\item[(h1)] the bound of Lemma~\ref{lem:decomp} holds;
\item[(h2)] the inequality of Lemma~\ref{lem:deficit} holds;
\item[(h3)] the bounds on $|\tau|$ of Corollary~\ref{cor:boot} hold;
\item[(h4)] the inequality of Lemma~\ref{lem:remainder} holds.
\end{enumerate}
The supplement~\cite{supp} gives these constants exactly, states the hypotheses in full and documents the formal proofs.

\begin{table}[tbp]
\caption{Verification. ``Kernel'' means kernel-checked, and ``native'' that some finite computations are evaluated by compiled code.}\label{tab:verif}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{L{2.7cm}L{6.1cm}L{5.9cm}}
\toprule
result & how it is checked & in Lean\\
\midrule
the results of Section~\ref{sec:trunc} and Proposition~\ref{prop:duality} & proofs in the text & kernel; Lemma~\ref{lem:D4} via the covolume of $\sqrt2D_4$, without identifying $V_0$ as the 24-cell\\
the certificate of Theorem~\ref{thm:cert} & identities at the sample points and the identity fixing $\kappa$, right-hand sides $-\omega_1^+$, $p_2$, $-p_3$, $0$: exact\newline blocks positive definite: Cholesky, ball arithmetic\newline unisolvence of the sample sets ($17$ points for pairs; $204$ and $3679$, the dimensions of the $S_3$- and $S_4$-invariant polynomials of degree $\le16$): full rank modulo a prime\newline triple and quadruple identities on the principal lattices $\{a/16:\ a\in\mathbb Z_{\ge0}^m,\ |a|\le16\}$, $m=3,6$, without invariance assumptions: exact & polynomials $g$ of Section~\ref{sec:cert} nonnegative on their pieces: kernel\newline these facts, except those on the principal lattices, and $K(\emptyset,\emptyset)+23\mu=1828197/156250$ with $\mu>0$: kernel\newline Theorem~\ref{thm:cert} for the certificate: native, under (H1) and (H2)\\
Lemma~\ref{lem:approx} & interval arithmetic (Section~\ref{sec:approx}) & (1): kernel, with $\omega_1^+$ read natively from the certificate\newline (2): closed form of $\omega_2$ kernel, inequality native\newline (3): not formalised\\
Theorem~\ref{thm:main} & proof in Section~\ref{sec:proof} & kernel, from the bound of Theorem~\ref{thm:cert}, Lemma~\ref{lem:approx}, \cite{Mus} and~\cite{LLdMK}\newline for the certificate: native, under (H1), (H2), Lemma~\ref{lem:approx}(3), \cite{Mus} and~\cite{LLdMK}\\
facts on $D_4$ and $J_0$ (Section~\ref{ssec:roots}) & exact, with $J_0$ by vertex enumeration & counts of roots, contact pairs and contact triangles: kernel\\
Lemma~\ref{lem:Lambda} & spectrum of $\Lambda^{\top}\Lambda$: exact, in two coordinate systems & $\ker\Lambda$, $|\Lambda\tau|\ge|\tau|$ for $\tau\perp\ker\Lambda$, $\|\Lambda\|=2$ and the constant stress: kernel\newline the rest of the spectrum: not formalised\\
$C_r^2\le191/100$ (Lemma~\ref{lem:rigid}) & exact identity; $M_0\ge0$ entrywise, $N_0\succeq0$ of rank $90$ by $LDL^{\top}$ & the certificate: kernel; it enters only through (h3)\\
$\Hs$ (Lemma~\ref{lem:deriv}(2)) & exact $LDL^{\top}$ and spectra\newline eigenvalues of $\Hs_{\tau\tau}$: $0,1/6,2/3,1,4/3,5/3$, multiplicities $15,16,12,12,9,8$\newline characteristic polynomial of $Z$: $(x+8)^{14}(x+20/3)^9(x-4)$\newline in the coordinates $\tau^{\rm s}$, equal to the Hessian of the volume of $P$ computed in~\cite{supp} & parts (a)--(d), with the eigenvalue $5/3$ and $\|L\|^2=12$ as upper bounds, (c) as $\Hs(\xi,\xi)\ge-8|\eta|^2$, without $\|E+M_\sigma L\|=6$; the characteristic polynomial of $Z$; the identity with the matrix of~\cite{supp}: kernel\\
Lemma~\ref{lem:deriv}(1) & derivatives of $S,\Pi,\Theta$ at $\zeta_0$: ball arithmetic, within $10^{-22}$ of the rationals\newline $\|\Phi_{hu}^0\|=4$ and $0\preceq\Phi_{uu}^0\preceq(3/2)I$: exact & the derivative values: not formalised\\
Lemma~\ref{lem:remainder} & third derivatives of $\Pi,\Theta$ on $\mathbf B_1,\dots,\mathbf B_5$: Taylor models in ball arithmetic (Appendix~\ref{app:remainder}) & not formalised; enters as (h4)\\
(C1)--(C6) and $\Gamma$ (Tables~\ref{tab:pairs} and~\ref{tab:mainrow}) & ball arithmetic & $\Gamma\ge0.2437$ from the certified constants: kernel\\
Theorem~\ref{thm:local} & proof in Section~\ref{sec:local} & kernel, from (h0)--(h4), for $c=0$, without identifying $V_0$ with the regular 24-cell\newline Lemma~\ref{lem:hull} and inequality~\eqref{eq:schur}: kernel\\
\bottomrule
\end{tabular}
\end{table}

\appendix

\section{Proofs for \texorpdfstring{Section~\ref{sec:local}}{Section 7}}\label{app:proofs}

Throughout, the notation of Section~\ref{sec:local} is in force, with $\bar d=D_{\rm eff}$ and conditions (C2)--(C4) of Section~\ref{ssec:assembly}. In particular $\bar d$ bounds $\|d\|$ and every $|d_i|$, and $0\le\eta_i\le\bar\eta$.

\subsection{The square overlaps}\label{app:square}

We prove the second inequality of Lemma~\ref{lem:decomp}. Let $Q$ be a square at the vertex $v_k$, formed by the orthogonal pairs $\{a_1,a'_1\}$ and $\{a_2,a'_2\}$. Apply Lemma~\ref{lem:pair} to each pair, with $w=w_{a_r}$, $w'=w_{a'_r}$, $h=h_{a_r}$ and $h'=h_{a'_r}$, and denote the resulting quantities by $\alpha_r,\alpha'_r,p_r,n_r,\check h_r,\hat c_r,\hat g_r$ for $r=1,2$. Suppose the four caps of $Q$ meet, so that $\hat g_1,\hat g_2>0$. By Lemma~\ref{lem:pair}, a common point $x$ satisfies
\[
\hat c_1<\langle x,p_1\rangle<\sqrt2,\qquad |\langle x,n_1\rangle-\check h_1|<\frac{\alpha_1}{\alpha'_1}\bigl(\langle x,p_1\rangle-\hat c_1\bigr),\qquad |\langle x,n_2\rangle-\check h_2|<\frac{\alpha_2}{\alpha'_2}\,\hat g_2 ,
\]
the last because $\langle x,p_2\rangle<\sqrt2$. Let $\mathrm{Pr}$ be the orthogonal projection onto the plane orthogonal to $p_1$ and $n_1$. For fixed $\langle x,p_1\rangle$ and $\langle x,n_1\rangle$, the projection $\mathrm{Pr}\,x$ lies in a disc of radius $(2-\langle x,p_1\rangle^2)^{1/2}$ and in a strip of width $2(\alpha_2/\alpha'_2)\hat g_2/|\mathrm{Pr}\,n_2|$. Put $\lambda=\sqrt2-\langle x,p_1\rangle\in(0,\hat g_1)$. Then $\langle x,p_1\rangle-\hat c_1=\hat g_1-\lambda$ and $2-\langle x,p_1\rangle^2\le2\sqrt2\,\lambda$, so
\[
\vol\Bigl(\bigcap_{a\in Q}K_{y_a}\Bigr)\le\int_0^{\hat g_1}2\frac{\alpha_1}{\alpha'_1}(\hat g_1-\lambda)\cdot4\frac{\alpha_2}{\alpha'_2}\frac{\hat g_2}{|\mathrm{Pr}\,n_2|}(2\sqrt2\,\lambda)^{1/2}\,d\lambda=\frac{32}{15}2^{3/4}\frac{\alpha_1\alpha_2}{\alpha'_1\alpha'_2}\frac{\hat g_1^{5/2}\hat g_2}{|\mathrm{Pr}\,n_2|},
\]
and the same holds with $1$ and $2$ exchanged. By Lemma~\ref{lem:gauge}(6), $\alpha_r/\alpha'_r=((1+u)/(1-u))^{1/2}\le((1+\bar u_\perp)/(1-\bar u_\perp))^{1/2}$. As in the proof of Lemma~\ref{lem:activity}, $|p_r-v_k|\le2\sqrt2\,\bar d$, and likewise $|n_r-f_{kj_r}|\le2\sqrt2\,\bar d$, where $j_r$ is the index of the pair. Since $f_{kj_2}$ is orthogonal to $v_k$ and $f_{kj_1}$, we get $|\langle n_2,p_1\rangle|,|\langle n_2,n_1\rangle|\le4\sqrt2\,\bar d$ and $|\mathrm{Pr}\,n_2|^2\ge1-64\bar d^2$. With $\hat g_r\le u_{a_ra'_r}/\sqrt2\le\bar g$ (Lemma~\ref{lem:pair}) this gives
\[
\vol\Bigl(\bigcap_{a\in Q}K_{y_a}\Bigr)\le k_{\rm sq}\,\hat g_1\hat g_2\min(\hat g_1,\hat g_2)^{3/2}\le\tfrac12k_{\rm sq}\,\bar g^{3/2}\bigl(\hat g_1^2+\hat g_2^2\bigr).
\]
Each orthogonal pair lies in exactly two squares, and $\hat g^+\le u^+/\sqrt2$ for each pair, so the sum over all squares is at most $\frac12k_{\rm sq}\bar g^{3/2}\sum_O(u_{ij}^+)^2$. By Lemma~\ref{lem:gauge}(3) and Lemma~\ref{lem:Lambda}(3),
\[
\Bigl(\sum_Ou_{ij}^2\Bigr)^{1/2}\le\|\Lambda_O\|\,|\tau|+\Bigl(\sum_O|d_i|^2|d_j|^2\Bigr)^{1/2}\le\bigl(2+\sqrt3\,\bar d\chi^{1/2}\bigr)|\tau| ,
\]
because each root lies in six orthogonal pairs, so that $\sum_O|d_i|^2|d_j|^2\le\frac{\bar d^2}2\sum_O(|d_i|^2+|d_j|^2)=3\bar d^2\|d\|^2\le3\bar d^2\chi|\tau|^2$. This proves $\mathcal N\ge-A_{\rm sq}|\tau|^2$.

\subsection{The hull deficit}\label{app:hull}

We prove Lemma~\ref{lem:deficit}. Put $\varepsilon_q=2\bar\eta/(1+\bar\eta)+2\bar d$. Then $|q_i-2u_i|\le2(1-1/h_i)+2|d_i|\le\varepsilon_q$ for all $i$. By (C3), $\varepsilon_q<\sqrt2$; on the certified pairs of Table~\ref{tab:pairs}, $\varepsilon_q\le0.0755$. This condition is used three times: for the positive factor $1-\varepsilon_q/\sqrt2$ in (a), for $\langle x,v_k\rangle>0$ on $C_k$, which makes $t_*$ well defined in Lemma~\ref{lem:height}(2), and for $\sqrt2-\hat\Delta>0$ in $t_{\max}$.

\emph{(a) Localisation.} For a unit vector $e$, the support functions satisfy $h_J(e)\ge\max_i\langle q_i,e\rangle\ge h_{J_0}(e)-\varepsilon_q\ge(1-\varepsilon_q/\sqrt2)\,h_{J_0}(e)$, because $h_{J_0}\ge\sqrt2$. Since $1-\varepsilon_q/\sqrt2>0$, the right-hand side is the support function of $(1-\varepsilon_q/\sqrt2)J_0$, so $J\supseteq(1-\varepsilon_q/\sqrt2)J_0=\{x:\langle x,v_k\rangle\le\sqrt2-\varepsilon_q\text{ for all }k\}$. So $(P\cap B)\setminus J$ is contained in the union of the sets $X_k=(P\cap C_k)\setminus J$, where $C_k=\{x\in B:\langle x,v_k\rangle>\sqrt2-\varepsilon_q\}$. For $x\in C_k$ we have $\langle x,v_k\rangle>\sqrt2-\varepsilon_q>0$, and the vector $z=x-\sqrt2v_k$ satisfies $|z|^2=|x|^2-2\sqrt2\langle x,v_k\rangle+2<2\sqrt2(\sqrt2-\langle x,v_k\rangle)<2\sqrt2\,\varepsilon_q$.

Fix $k$ for the rest of the proof, and write $v=v_k$ and $f_j=f_{kj}$. For $j=1,2,3$ write $j+=a_{kj}$ and $j-=a'_{kj}$, so that $u_{j\pm}=(v\pm f_j)/\sqrt2$. For $b\in N(k)$ let $j(b)$ be its pair and $s_b=\pm1$ its sign. For $x\in\R^4$ write $z=x-\sqrt2v=z_0v+z_\perp$ with $z_\perp=\sum_lz_lf_l$. Since $q_b=(2/h_b)(u_b+d_b)$,
\[
q_b-\sqrt2v=\theta_bv+P_b,\qquad P_b=s_b\sqrt2\,f_{j(b)}+r_b,
\]
with $\theta_b=\sqrt2(h_b^{-1}-1)+2h_b^{-1}\langle v,d_b\rangle$ and $r_b=s_b\sqrt2(h_b^{-1}-1)f_{j(b)}+2h_b^{-1}(d_b-\langle v,d_b\rangle v)$. If $b'$ is the partner of $b$, then $v=(u_b+u_{b'})/\sqrt2$, so $\langle v,d_b\rangle=(\langle u_{b'},t_b\rangle+n_b)/\sqrt2$ and $|\langle v,d_b\rangle|\le\bar\nu|d_b|$ with $\bar\nu=(1+\bar d/2)/\sqrt2$. Hence $|\theta_b|\le\sqrt2\eta_b+2\bar\nu|d_b|$ and $|r_b|\le\sqrt2\eta_b+2|d_b|$. Put $\bar\theta_j=\frac12(\theta_{j+}+\theta_{j-})$, $\mathrm{spr}_j=\max_{l\ne j,\pm}|\theta_{l\pm}-\bar\theta_j|$ and $\bar r=\max_b|r_b|$.

\emph{(b) Height of the hull.} Let $\Omega=\conv\{q_b:b\in N(k)\}\subseteq J$, and let $\Omega^\perp$ be its orthogonal projection to $v^\perp$, which is the convex hull of the $P_b$. For $y\in\Omega^\perp$ let $\mathrm{hup}(y)$ and $\mathrm{low}(y)$ be the largest and the smallest $t$ with $\sqrt2v+y+tv\in\Omega$. For $y\in v^\perp$ write $y_l=\langle y,f_l\rangle$ and $|y|_1=\sum_l|y_l|$.

\begin{lemma}\label{lem:height}
\begin{enumerate}
\item If $|y|_1+\sqrt3\,\bar r\le\sqrt2$, then $y\in\Omega^\perp$ and, for each $j$, with $l_1,l_2$ the other two indices,
\[
\mathrm{hup}(y)\ \ge\ \bar\theta_j-\frac{|y_j|+\bar r}{2\sqrt2}\,|\theta_{j+}-\theta_{j-}|-\frac{|y_{l_1}|+|y_{l_2}|+2\bar r}{\sqrt2}\,\mathrm{spr}_j .
\]
\item Let $x\in C_k$, $z=x-\sqrt2v$ and $\hat\theta\ge\max_b|\theta_b|$, and suppose that $t|z_\perp|_1+\sqrt3\,\bar r<\sqrt2$ for all $t\in[1,t_*]$, where $t_*=(\sqrt2+\hat\theta)/(\sqrt2+z_0)$; note that $t_*>1$, because $z_0<0$ for $x\in B$. If $x\notin J$, then $z_0>\mathrm{hup}(z_\perp)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For $y'\in v^\perp$ define $\lambda^0(y')\in\R^{N(k)}$ by $\lambda^0_{l\pm}(y')=\max(\pm y'_l,0)/\sqrt2$ for $l\ne j$ and $\lambda^0_{j\pm}(y')=\frac12(1-a(y'))\pm y'_j/(2\sqrt2)$, where $a(y')=(|y'_{l_1}|+|y'_{l_2}|)/\sqrt2$. Then $\lambda^0$ is continuous, $\sum_b\lambda^0_b=1$, $\sum_b\lambda^0_b(y')\,s_b\sqrt2f_{j(b)}=y'$, and $\lambda^0(y')\ge0$ if and only if $|y'|_1\le\sqrt2$. On the closed ball of radius $\bar r$ about $y$ we have $|y'|_1\le|y|_1+\sqrt3|y'-y|\le\sqrt2$, so $\lambda^0\ge0$ there, and the continuous map $y'\mapsto y-\sum_b\lambda^0_b(y')r_b$ maps this ball into itself. By Brouwer's theorem it has a fixed point $y^*$. With $\lambda=\lambda^0(y^*)$ we get $\lambda\ge0$, $\sum_b\lambda_b=1$ and $\sum_b\lambda_bP_b=y^*+\sum_b\lambda_br_b=y$. So $y\in\Omega^\perp$, and $\sum_b\lambda_bq_b=\sqrt2v+y+(\sum_b\lambda_b\theta_b)v\in\Omega$, whence $\mathrm{hup}(y)\ge\sum_b\lambda_b\theta_b$. For $l\ne j$ only one of $\lambda_{l+},\lambda_{l-}$ is nonzero, so
\[
\sum_b\lambda_b\theta_b=\bar\theta_j+\frac{y^*_j}{2\sqrt2}(\theta_{j+}-\theta_{j-})+\sum_{l\ne j}\frac{|y^*_l|}{\sqrt2}\bigl(\theta_{l,\pm}-\bar\theta_j\bigr),
\]
with the sign of $y^*_l$ in $\theta_{l,\pm}$. Since $|y^*_l|\le|y_l|+\bar r$, the bound follows.

(2) We show that $z_0\le\mathrm{hup}(z_\perp)$ implies $x\in J$; here $z_\perp\in\Omega^\perp$ by (1). For $t\ge1$ we have $tx=\sqrt2v+tz_\perp+\varrho(t)v$ with $\varrho(t)=t(\sqrt2+z_0)-\sqrt2$. Since $\sqrt2+z_0=\langle x,v\rangle>0$, $\varrho$ is increasing, and $\varrho(t_*)=\hat\theta$. By (1), every $tz_\perp$ with $t\in[1,t_*]$ lies in the interior of $\Omega^\perp$, where $\mathrm{hup}$ is concave and $\mathrm{low}$ is convex, hence both are continuous. Every point of $\Omega$ has height in $[\min_b\theta_b,\max_b\theta_b]$, so $\mathrm{low}\le\mathrm{hup}\le\hat\theta$. If $z_0\ge\mathrm{low}(z_\perp)$, then $x\in\Omega$. Otherwise $\varrho(t)-\mathrm{low}(tz_\perp)$ is negative at $t=1$ and nonnegative at $t=t_*$, so it vanishes at some $t_1\in(1,t_*]$. Then $\mathrm{low}(t_1z_\perp)=\varrho(t_1)\le\mathrm{hup}(t_1z_\perp)$, so $t_1x\in\Omega$ and $x=t_1^{-1}(t_1x)\in\conv(\{0\}\cup\Omega)\subseteq J$.
\end{proof}

Let $\hat\Delta\ge-z_0$, $\tilde Y\ge\max_l|z_l|$ and $\hat r\ge\bar r$ be bounds valid on $X_k$, and $\hat\theta\ge\max_b|\theta_b|$. Then $t_*\le t_{\max}:=1+(\hat\theta+\hat\Delta)/(\sqrt2-\hat\Delta)$ on $X_k$. If
\begin{equation}\label{eq:region}
3\,t_{\max}\tilde Y+\sqrt3\,\hat r<\sqrt2 ,
\end{equation}
then Lemma~\ref{lem:height}(2) applies on $X_k$, and every $x\in X_k$ satisfies $z_0>\bar\theta_j-\mathrm{err}_j(z)$ for each $j$, where
\[
\mathrm{err}_j(z)=\frac{|z_j|+\bar r}{2\sqrt2}\,|\theta_{j+}-\theta_{j-}|+\frac{|z_{l_1}|+|z_{l_2}|+2\bar r}{\sqrt2}\,\mathrm{spr}_j .
\]

\emph{(c) Volume.} For $b\in N(k)$ put $\psi_b=h_b-\sqrt2\langle v,w_b\rangle=\eta_b-\sqrt2\langle v,d_b\rangle$, and for each pair $l$ put $m_l=(\psi_{l+}+\psi_{l-})/\sqrt2$ and $o_l=(\psi_{l+}-\psi_{l-})/\sqrt2$. Let $x\in X_k$. Then $z_0<0$ because $\langle x,v\rangle\le|x|<\sqrt2$, and the facet inequalities $\langle x,w_{l\pm}\rangle\le h_{l\pm}$ read $(z_0\pm z_l)/\sqrt2\le\psi_{l\pm}-\langle z,d_{l\pm}\rangle$. Hence $z_l$ lies in the interval
\[
I_l=\bigl[\,o_l-(m_l-z_0)-\sqrt2|z||d_{l-}|,\ \ o_l+(m_l-z_0)+\sqrt2|z||d_{l+}|\,\bigr].
\]
Let $\bar Y\ge\sup_{X_k}|z|$, put $\Delta_j=-\bar\theta_j+\sup_{X_k}\mathrm{err}_j$ and $\Delta_*=\min_j\Delta_j$, and for $l=1,2,3$ put
\[
H_l=m_l+\Delta_*+\frac{\bar Y}{\sqrt2}\bigl(|d_{l+}|+|d_{l-}|\bigr),\qquad H_l^+=\max(H_l,0).
\]
By (b), $0<-z_0<\Delta_*$ on $X_k$, so $X_k=\emptyset$ if $\Delta_*\le0$. For $x\in X_k$ the interval $I_l$ has length $2(m_l-z_0)+\sqrt2|z|(|d_{l+}|+|d_{l-}|)\le2H_l$, so $X_k=\emptyset$ if some $H_l<0$. In every case $X_k$ lies in the set of $z$ with $0<-z_0<\Delta_*^+$ and each $z_l$ in an interval of length $2H_l^+$, and integrating over $z_1,z_2,z_3$ and then over $z_0$ gives
\[
\vol(X_k)\le\Delta_*^+\prod_{l=1}^32H_l^+ .
\]
Put $\alpha_j=\sqrt2\,\Delta_j^+$, $\gamma_l=\sqrt2\,\bigl(m_l+\frac{\bar Y}{\sqrt2}(|d_{l+}|+|d_{l-}|)\bigr)^+$, $W_k=\sum_j\max(\alpha_j,\gamma_j)$ and $\alpha_{\min}=\min_j\alpha_j=\sqrt2\,\Delta_*^+\le W_k/3$. If $\Delta_*\le0$, then $X_k=\emptyset$ and the next display holds trivially. If $\Delta_*>0$, then $\sqrt2\,H_l^+\le\gamma_l+\alpha_{\min}$ for each $l$: if $H_l\ge0$ this follows from the definitions, and otherwise the left-hand side is $0$. By the arithmetic--geometric mean inequality,
\[
\vol(X_k)\le2\alpha_{\min}\prod_l(\gamma_l+\alpha_{\min})\le2\alpha_{\min}\Bigl(\frac{W_k}3+\alpha_{\min}\Bigr)^3\le\frac{16}{81}W_k^4 .
\]

\emph{(d) Second-order bookkeeping.} Write $e_j=\eta_{j+}+\eta_{j-}$ and $u_j=u_{j+,j-}$. From $\langle v,d_{j+}+d_{j-}\rangle=\bigl(u_j-\langle d_{j+},d_{j-}\rangle-\frac12(|d_{j+}|^2+|d_{j-}|^2)\bigr)/\sqrt2$, $0\le1-h_b^{-1}\le\eta_b$ and $|\langle v,d_b\rangle|\le\bar\nu|d_b|$ we get
\[
-\bar\theta_j\le\frac{e_j-u_j}{\sqrt2}+\varpi_j,\qquad m_j\le\frac{e_j-u_j}{\sqrt2}+\varpi'_j,
\]
with $\varpi_j=(\bar d/\sqrt2+\bar\nu\bar\eta)(|d_{j+}|+|d_{j-}|)$ and $\varpi'_j=(\bar d/\sqrt2)(|d_{j+}|+|d_{j-}|)$. By Lemma~\ref{lem:gauge}(3), $u_j=(\Lambda_O\tau)_{j+,j-}+\langle d_{j+},d_{j-}\rangle$. Put
\[
R_{kj}=2|\langle d_{j+},d_{j-}\rangle|+\sqrt2\bigl(\varpi_j+\varpi'_j+\sup_{X_k}\mathrm{err}_j\bigr)+\bar Y\bigl(|d_{j+}|+|d_{j-}|\bigr),\qquad R_k=\sum_jR_{kj} .
\]
If $X_k\ne\emptyset$, every $\Delta_j$ is positive, and $\alpha_j$ and $\gamma_j$ are at most $e_j-(\Lambda_O\tau)_{j+,j-}+R_{kj}$, which is therefore positive. Summing over $j$ gives $W_k\le\sum_je_{kj}-\sigma_k(\tau)+R_k$, so
\[
\vol(X_k)\le\tfrac{16}{81}\bar M^2\Bigl(\sum_je_{kj}-\sigma_k(\tau)+R_k\Bigr)^2
\]
for any bound $\bar M\ge W_k$.

\emph{A priori bounds.} Put $d_2=\sqrt2\,\bar d\ge|d_{l+}|+|d_{l-}|$ and
\begin{gather*}
\bar u_O=\min\bigl(\bar u_\perp,\ d_2+\tfrac12\bar d^2\bigr),\quad \hat\theta=\sqrt2\bar\eta+2\bar\nu\bar d,\quad \hat r=\sqrt2\bar\eta+2\bar d,\quad \widehat{\Delta\theta}=\sqrt2\bar\eta+2\bar\nu d_2,\\
\widehat{\mathrm{spr}}=\hat\theta+\sqrt2\bar\eta+\bar\nu d_2,\quad \hat o=\bar\eta/\sqrt2+\bar\nu d_2,\quad \hat\varpi=(\bar d/\sqrt2+\bar\nu\bar\eta)d_2,\quad \hat\varpi'=(\bar d/\sqrt2)d_2,\\
\hat m=(2\bar\eta+\bar u_O)/\sqrt2+\hat\varpi',\qquad \hat K=(2\bar\eta+\bar u_O)/\sqrt2+\hat\varpi .
\end{gather*}
These bound $|u_l|$ on $O$, $|\theta_b|$, $|r_b|$, $|\theta_{j+}-\theta_{j-}|$, $\mathrm{spr}_j$, $|o_l|$, $\varpi_j$, $\varpi'_j$, $m_l$ and $-\bar\theta_j$, respectively. Start with $\hat\Delta=\varepsilon_q$ and $\bar Y=(2\sqrt2\,\varepsilon_q)^{1/2}$, which are valid by (a), and repeat the following step. Put $\tilde Y=\hat o+\hat m+\hat\Delta+\sqrt2\bar Y\bar d$, which bounds $|z_l|$ by (c); replace $\bar Y$ by $\min(\bar Y,\hat\Delta+\sqrt3\tilde Y)$ and recompute $\tilde Y$; check~\eqref{eq:region}; put
\[
\mathrm{err}=\frac{\tilde Y+\hat r}{2\sqrt2}\,\widehat{\Delta\theta}+\frac{2\tilde Y+2\hat r}{\sqrt2}\,\widehat{\mathrm{spr}}\ \ge\ \sup_{X_k}\mathrm{err}_j ,
\]
and replace $\hat\Delta$ by $\min(\hat\Delta,\hat K+\mathrm{err})$. Each step derives valid bounds from valid ones, so the bounds after any number of steps may be used. Then $R_k\le R_{\max}:=3\bigl(\frac12d_2^2+\sqrt2\hat\varpi+\sqrt2\hat\varpi'+\sqrt2\,\mathrm{err}+\bar Yd_2\bigr)$. By (d), $\alpha_j$ and $\gamma_j$ are at most $2\bar\eta+\bar u_O+R_{\max}/3$, so $\bar M=3(2\bar\eta+\bar u_O)+R_{\max}$ bounds $W_k$.

\emph{Summation.} Put $f_1=\frac12(\tilde Y+\hat r)$ and $f_2=2(\tilde Y+\hat r)$. Then $\sqrt2\sup_{X_k}\mathrm{err}_j\le f_1|\theta_{j+}-\theta_{j-}|+f_2\,\mathrm{spr}_j$, and
\begin{gather*}
|\theta_{j+}-\theta_{j-}|\le\sqrt2|\eta_{j+}-\eta_{j-}|+2\bar\nu(|d_{j+}|+|d_{j-}|),\\
\mathrm{spr}_j\le\sqrt2\sum_{b\notin j}\eta_b+2\bar\nu\sum_{b\notin j}|d_b|+\frac{e_j}{\sqrt2}+\bar\nu(|d_{j+}|+|d_{j-}|),
\end{gather*}
where $b\notin j$ runs over the four elements of $N(k)$ outside the pair $j$. With $2|\langle d_{j+},d_{j-}\rangle|\le\frac12d_2(|d_{j+}|+|d_{j-}|)$ this gives
\[
R_{kj}\le C_1(|d_{j+}|+|d_{j-}|)+C_2|\eta_{j+}-\eta_{j-}|+C_3\sum_{b\notin j}\eta_b+C_4\sum_{b\notin j}|d_b|+C_5e_j ,
\]
with $C_1=\frac12d_2+2\bar d+\sqrt2\bar\nu\bar\eta+\bar Y+2\bar\nu f_1+\bar\nu f_2$, $C_2=\sqrt2f_1$, $C_3=\sqrt2f_2$, $C_4=2\bar\nu f_2$ and $C_5=f_2/\sqrt2$. Sum over the $72$ pairs $(k,j)$. Each root lies in six orthogonal pairs and in six sets $N(k)$, so
\begin{gather*}
\sum(|d_{j+}|^2+|d_{j-}|^2)=6\|d\|^2,\qquad \sum\sum_{b\notin j}|d_b|^2=12\|d\|^2,\\
\sum|\eta_{j+}-\eta_{j-}|^2\le6|\eta|^2,\qquad \sum e_j^2\le12|\eta|^2,\qquad \sum\sum_{b\notin j}\eta_b^2=12|\eta|^2 ,
\end{gather*}
and $\|d\|^2\le\chi|\tau|^2$. By $(\sum_jR_{kj})^2\le3\sum_jR_{kj}^2$ and the Cauchy--Schwarz inequality $(\sum_ic_iy_i)^2\le(\sum_ic_i)(\sum_ic_iy_i^2)$ for $c_i\ge0$, with $C_{\rm tot}=2C_1+C_2+4C_3+4C_4+C_5$,
\[
\sum_kR_k^2\le S_t|\tau|^2+S_e|\eta|^2,\qquad S_t=3C_{\rm tot}(6C_1+12C_4)\chi,\qquad S_e=3C_{\rm tot}(6C_2+12C_3+12C_5).
\]
Finally put $w(\eta)=(E+M_\sigma L)\eta$. Since $\sum_je_{kj}=(E\eta)_k$ and $\sigma_k(\tau)=\sigma_k(\tau')-(M_\sigma L\eta)_k$, we have $\sum_je_{kj}-\sigma_k(\tau)=w_k(\eta)-\sigma_k(\tau')$, and $|w(\eta)|\le6|\eta|$ by Lemma~\ref{lem:deriv}(2)(d). For $\kappa_2,\kappa_3>0$ it follows that
\begin{multline*}
\sum_k\vol(X_k)\le\tfrac{16}{81}\bar M^2\Bigl[(1+\kappa_2)\sum_k\sigma_k(\tau')^2\\
+(1+\kappa_2^{-1})\bigl((1+\kappa_3)\,36|\eta|^2+(1+\kappa_3^{-1})(S_t|\tau|^2+S_e|\eta|^2)\bigr)\Bigr],
\end{multline*}
which is Lemma~\ref{lem:deficit} with
\begin{equation}\label{eq:hullconst}
\begin{gathered}
A_\sigma=\tfrac{16}{81}\bar M^2(1+\kappa_2),\qquad A_t^{\rm h}=\tfrac{16}{81}\bar M^2(1+\kappa_2^{-1})(1+\kappa_3^{-1})S_t,\\
A_e^{\rm h}=\tfrac{16}{81}\bar M^2(1+\kappa_2^{-1})\bigl(36(1+\kappa_3)+(1+\kappa_3^{-1})S_e\bigr).
\end{gathered}
\end{equation}

\subsection{The third-order remainder}\label{app:remainder}

We prove Lemma~\ref{lem:remainder}. By the symmetry of $D_4$, which acts transitively on roots, contact pairs and contact triangles, and the symmetry of $\Pi$ in $h_1,h_2$ and of $\Theta$ under permutations of its three vectors, the derivatives of $\Phi$ at $\zeta_0$ are $g_h=-S'+8\Pi_{h_1}-12\Theta_{h_1}$ and $g_u=\Pi_u-3\Theta_{u_{12}}$, and
\begin{align*}
(\Phi_{hh})_{kl}&=\begin{cases}-S''+8\Pi_{h_1h_1}-12\Theta_{h_1h_1}&\text{if }k=l,\\ \Pi_{h_1h_2}-3\Theta_{h_1h_2}&\text{if }\{k,l\}\in T,\\ 0&\text{otherwise},\end{cases}\\
(\Phi_{hu})_{k,ij}&=\begin{cases}\Pi_{h_1u}-3\Theta_{h_1u_{12}}&\text{if }k\in\{i,j\},\\ -\Theta_{h_3u_{12}}&\text{if }\{i,j,k\}\text{ is a contact triangle},\\ 0&\text{otherwise},\end{cases}\\
(\Phi_{uu})_{ef}&=\begin{cases}\Pi_{uu}-3\Theta_{u_{12}u_{12}}&\text{if }e=f,\\ -\Theta_{u_{12}u_{13}}&\text{if }e\ne f\text{ lie in a common contact triangle},\\ 0&\text{otherwise},\end{cases}
\end{align*}
with all partial derivatives of $S,\Pi,\Theta$ taken at $h=1$, $u=\frac12$. These partial derivatives, of order at most two, are enclosed in ball arithmetic with radius at most $6\cdot10^{-37}$, and the resulting values lie within $10^{-22}$ of $\frac43,\frac14,-4,1,-1,\frac13,1,-\frac16$, which is Lemma~\ref{lem:deriv}(1). Hence $D^2\Phi(\zeta_0)-D^2\Phi^0$ is a symmetric matrix with at most $29$ nonzero entries in each row ($9+20$ in a row of a height, $5+7$ in a row of an inner product), all at most $10^{-22}$ in absolute value, and its norm is at most $2.9\cdot10^{-21}$. Since
\[
\widetilde\Hs(\xi,\xi)-\Hs(\xi,\xi)=\bigl(2g_u-\tfrac12\bigr)Q_t(\tau)+\bigl(D^2\Phi(\zeta_0)-D^2\Phi^0\bigr)\bigl[(\eta,\Lambda\tau)\bigr]^2 ,
\]
$|Q_t(\tau)|\le6|\tau|^2$ (each root lies in eight contact pairs) and $\|\Lambda\|=2$, we obtain $|\widetilde\Hs(\xi,\xi)-\Hs(\xi,\xi)|\le1.2\cdot10^{-21}|\tau|^2+2.9\cdot10^{-21}(|\eta|^2+4|\tau|^2)\le1.3\cdot10^{-20}|\xi|^2$, which is the first claim of Lemma~\ref{lem:deriv}(2). Consequently $g_h\ge\frac43-\varepsilon_0$ and $0<g_u\le\frac14+\varepsilon_0$. The matrix $\Phi_{hu}-\Phi_{hu}^0$ has at most $20$ nonzero entries in each row and $5$ in each column, all at most $\varepsilon_0$, so $\|\Phi_{hu}\|\le4+10\varepsilon_0$. The matrix $\Phi_{uu}-\Phi_{uu}^0$ has at most $7$ nonzero entries in each row, so $\|\Phi_{uu}\|\le\frac32+7\varepsilon_0$ and $\Phi_{uu}\succeq-7\varepsilon_0I$. Finally $\|\widetilde\Hs-\Hs\|\le1.3\cdot10^{-20}\le96\,\varepsilon_0$.

Each local term $f\in\{S(h_i),\Pi(h_i,h_j;u_{ij}),\Theta(\dots)\}$ is real-analytic on the box: its closed form is valid there, the vertex of the corresponding cone lying inside the ball~\cite{supp}. The box is convex and contains $\zeta_0$ and, by Lemma~\ref{lem:gauge}(5),(6), the actual arguments. So $f(\zeta_0+\Delta)=f(\zeta_0)+Df[\Delta]+\frac12D^2f[\Delta]^2+\frac16D^3f(\zeta^*)[\Delta]^3$ for some $\zeta^*$ on the segment. Summing over the local terms and substituting $\Delta h=\eta$, $\Delta u=\Lambda\tau+c$ and $\sum_T\Delta u_{ij}=Q_d$ (Lemma~\ref{lem:gauge}(3)) gives
\[
\Phi=8+g_hs+\tfrac12\widetilde\Hs(\xi,\xi)+g_u\bigl(Q_d-Q_t(\tau)\bigr)+D^2\Phi(\zeta_0)\bigl[(\eta,\Lambda\tau),(0,c)\bigr]+\tfrac12c^{\top}\Phi_{uu}c+R_\Phi ,
\]
where $R_\Phi$ is the sum of the cubic terms. We bound the terms in turn. First, $g_hs\ge(\frac43-\varepsilon_0)s$ and $\frac12\widetilde\Hs(\xi,\xi)\ge\frac12\Hs(\xi,\xi)-48\varepsilon_0(|\tau|^2+|\eta|^2)$. By Lemma~\ref{lem:gauge}(4), $g_u(Q_d-Q_t)\ge-(\frac14+\varepsilon_0)(2\sqrt3\chi\bar d+\chi^2\bar d^2)|\tau|^2$. The next term is $\eta^{\top}\Phi_{hu}c+(\Lambda\tau)^{\top}\Phi_{uu}c$, and $|c|\le3\bar d\|d\|\le c_*|\tau|$ with $c_*=3\bar d\chi^{1/2}$. So for any $\kappa_1>0$ it is at least
\[
-(4+10\varepsilon_0)c_*|\eta||\tau|-2(\tfrac32+7\varepsilon_0)c_*|\tau|^2\ \ge\ -c_*\Bigl((2+5\varepsilon_0)\bigl(\kappa_1^{-1}|\eta|^2+\kappa_1|\tau|^2\bigr)+(3+14\varepsilon_0)|\tau|^2\Bigr).
\]
Further, $\frac12c^{\top}\Phi_{uu}c\ge-\frac72\varepsilon_0c_*^2|\tau|^2$.

For the cubic terms let $M_{abc}$ be an upper bound for $|\partial_a\partial_b\partial_cf|$ on the box, for each local term $f$ and each multi-index of order three. These bounds come from closed forms of lower derivatives. For the pair term,
\begin{gather*}
\frac{\partial\Pi}{\partial h_1}=-\frac\pi3\Bigl(2(2-h_1^2)^{3/2}-3(2-h_1^2)\frac{h_2-uh_1}{(1-u^2)^{1/2}}+\frac{(h_2-uh_1)^3}{(1-u^2)^{3/2}}\Bigr),\\
\frac{\partial\Pi}{\partial u}=\frac{\pi}{4(1-u^2)^{1/2}}\Bigl(2-\frac{h_1^2+h_2^2-2uh_1h_2}{1-u^2}\Bigr)^2,
\end{gather*}
and symmetrically in $h_2$. For the triple term,
\begin{gather*}
\frac{\partial\Theta}{\partial u_{ab}}=\frac1{2(1-u_{ab}^2)^{1/2}}\int_{F_{ab}}(2-|x|^2)\,dA,\\
\frac{\partial^2\Theta}{\partial h_a\partial h_b}=\frac{|F_{ab}|}{(1-u_{ab}^2)^{1/2}}\ \ (a\ne b),\qquad \frac{\partial^2\Theta}{\partial h_a^2}=\frac{h_a|\mathcal S_a|}{(2-h_a^2)^{1/2}}-\sum_{b\ne a}\frac{u_{ab}|F_{ab}|}{(1-u_{ab}^2)^{1/2}},
\end{gather*}
where $F_{ab}$ is the two-dimensional face of the region $\{|x|<\sqrt2,\ \langle x,w_c\rangle>h_c\ \forall c\}$ in the plane $\langle x,w_a\rangle=h_a$, $\langle x,w_b\rangle=h_b$ (a circular segment), and $\mathcal S_a$ is the part of the sphere $|x|=\sqrt2$ on the boundary of its face in the hyperplane $\langle x,w_a\rangle=h_a$ (the intersection of two spherical caps). These have closed forms in square roots and inverse cosines, valid on the boxes~\cite{supp}. A third partial derivative with an index $u$ is a second derivative of one of the forms for $\partial\Pi/\partial u$ or $\partial\Theta/\partial u_{ab}$, and the others are derivatives of the remaining forms. On each box these forms are expanded as Taylor models in ball arithmetic~\cite{Arb} on a cover of the box by cells. The required derivatives of the Taylor models are bounded on each cell, and the maxima over the cells, rounded up with a small safety factor, are the $M_{abc}$ (Table~\ref{tab:verif}). Then $\frac16|D^3f(\zeta^*)[\Delta]^3|\le\frac16\sum_{a,b,c}M_{abc}|\Delta_a||\Delta_b||\Delta_c|$, the sum over ordered triples of local variables. We use $|\Delta h_a|\le\bar\eta$ and $|\Delta u_b|\le\Delta_u:=\max(\bar u,\bar\eta)$, and group the triples by the number of Gram variables. With the symmetric nonnegative matrices $\mathcal M_{xy}[a,b]=\sum_{c\in y}M_{abc}$ for $a,b$ of type $x$ ($x,y\in\{h,u\}$), and $\|\mathcal M\|_\infty$ the largest row sum of $\mathcal M$,
\begin{multline*}
\tfrac16|D^3f(\zeta^*)[\Delta]^3|\le\tfrac16\Bigl[\bigl(\Delta_u\|\mathcal M_{uu}\|_\infty+3\bar\eta\|\mathcal M_{uh}\|_\infty\bigr)|\Delta u_{\rm loc}|^2\\
+\bigl(3\Delta_u\|\mathcal M_{hu}\|_\infty+\bar\eta\|\mathcal M_{hh}\|_\infty\bigr)|\Delta h_{\rm loc}|^2\Bigr],
\end{multline*}
where $\Delta u_{\rm loc}$ and $\Delta h_{\rm loc}$ are the local variables of $f$. Each $\Delta u_{ij}^2$ occurs in one $\Pi$ term and three $\Theta$ terms, and each $\eta_i^2$ in one $S$ term, eight $\Pi$ terms and twelve $\Theta$ terms. On $[1,1+\bar\eta]$ we have $|S'''(h)|=8\pi(h^2-1)(2-h^2)^{-1/2}\le M_S:=8\pi\bar\eta(2+\bar\eta)(2-(1+\bar\eta)^2)^{-1/2}$. Hence $|R_\Phi|\le R_u|\Delta u|^2+R_h|\eta|^2$, where
\begin{gather*}
R_u=\tfrac16\bigl[\Delta_u\lambda_{uu}(\Pi)+3\bar\eta\lambda_{uh}(\Pi)+3\bigl(\Delta_u\lambda_{uu}(\Theta)+3\bar\eta\lambda_{uh}(\Theta)\bigr)\bigr],\\
R_h=\tfrac16\bigl[M_S\bar\eta+8\bigl(3\Delta_u\lambda_{hu}(\Pi)+\bar\eta\lambda_{hh}(\Pi)\bigr)+12\bigl(3\Delta_u\lambda_{hu}(\Theta)+\bar\eta\lambda_{hh}(\Theta)\bigr)\bigr],
\end{gather*}
where $\lambda_{xy}(f)=\|\mathcal M_{xy}\|_\infty$ for the local term $f$, and $|\Delta u|\le|\Lambda\tau|+|c|\le(2+c_*)|\tau|$. For $\sigma=\frac1{125}$ (box $\mathbf B_1$) this gives $R_u\le0.049195$ and $R_h\le0.819561$, and for the row $(\rho,\sigma)=(\tfrac25,\tfrac3{100})$ of Table~\ref{tab:pairs} (box $\mathbf B_2$) it gives $R_u\le0.207857$ and $R_h\le3.389261$. Collecting the terms proves Lemma~\ref{lem:remainder} with
\begin{gather*}
A_t^{(3)}=\bigl(\tfrac14+\varepsilon_0\bigr)\bigl(2\sqrt3\chi\bar d+\chi^2\bar d^2\bigr)+c_*\bigl((2+5\varepsilon_0)\kappa_1+3+14\varepsilon_0\bigr)+\tfrac72\varepsilon_0c_*^2+R_u(2+c_*)^2+48\varepsilon_0,\\
A_e^{(3)}=c_*(2+5\varepsilon_0)/\kappa_1+R_h+48\varepsilon_0 .
\end{gather*}

\section*{Data availability}
The certificate and its checker, the interval-arithmetic proofs of Lemma~\ref{lem:approx}, the construction scripts, the exact computation behind Remark~\ref{rem:poly}, the programs and logs behind Section~\ref{sec:local} and the Lean projects of Section~\ref{sec:lean} are in~\cite{supp}.

\end{document}